\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,xcolor}
\usepackage{booktabs,array,enumitem,fancyhdr}
\usepackage[skip=8pt]{caption}
\usepackage{aliascnt}
\usepackage{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\definecolor{ink}{HTML}{153F52}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={How Small Can a Counterexample to the Modified Integer Round-Up Property Be?},pdfauthor={Nick Etz}}
\newcommand{\runin}[1]{\par\medskip\noindent\textbf{#1.}\ }

\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedtheorem}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{remark}{Remark}
\sharedtheorem{problem}{Problem}
\sharedtheorem{example}{Example}
\crefname{problem}{Problem}{Problems}

\newcommand{\LP}{\mathrm{LP}}
\newcommand{\OPT}{\mathrm{OPT}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\one}{\mathbf 1}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\tier}[1]{\textsf{[#1]}}

\title{\textbf{How Small Can a Counterexample to the\\ Modified Integer Round-Up Property Be?}}

\author{Nick Etz}
\date{December 26, 2026}

\begin{document}
\maketitle

\begin{abstract}
The modified integer round-up property (MIRUP) for bin packing asserts that $\OPT\le\lceil\LP\rceil+1$, where $\LP$ is the value of the Gilmore--Gomory configuration LP. It was disproved in 2026 by recursive constructions of astronomical size. We ask how small a counterexample can be. We prove that MIRUP holds whenever $\LP\le7$ and whenever there are at most $11$ distinct item sizes. So every counterexample has $\LP>7$, needs at least $10$ bins, and has at least $12$ distinct sizes. Previously MIRUP was known for $\LP\le4.75$ and some intervals up to $6.25$, and for at most seven sizes. The LP bound is proved by comparison trees, finite case analyses whose leaves carry exact integer certificates. The size bound rests on exact thresholds for when the bins of a rounded basic LP solution can be discarded. For $k=\lceil\LP\rceil\ge7$, we also prove MIRUP whenever the number of items larger than $1/k$ is within $\lfloor(k+1)/3\rfloor$ of its maximum $k(k-1)$. As an application, we show that the maximum gap of the exact-volume three-item instances of Yuan and Sun is $1$ when the pattern dimension is at most $d$, for every $5\le d\le13$. They had proved this for $d\le10$ and left $d=11$ open. We also construct an explicit counterexample with $\LP\approx4.3\cdot10^{37}$ and $1.29\cdot10^{38}$ items, about $95$ orders of magnitude fewer than in the smallest previously published example we know. All results are formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}
An instance of one-dimensional bin packing is a finite multiset of item sizes in $(0,1]$, to be packed into as few unit bins as possible. Write $\OPT$ for the least number of bins. Gilmore and Gomory~\cite{GG61} introduced the \emph{configuration LP}. Its variables are the feasible patterns, meaning multisets of sizes of total at most one. It minimizes the total weight on patterns subject to covering every item, and we write $\LP$ for its value. The relaxation is remarkably tight in practice. For a long time the conjecture that best described its worst case was the \emph{modified integer round-up property} of Scheithauer and Terno~\cite{ST95,ST97}:
\[
\OPT\ \le\ \lceil \LP\rceil + 1 .\tag{MIRUP}
\]
The \emph{integer round-up property} $\OPT=\lceil\LP\rceil$ had been refuted by Marcotte~\cite{Mar86}, and the search for small non-IRUP instances has its own literature~\cite{RST02,RST02b,KRSK15,CDDIM15}. The question closest to ours was settled there by computation: Ripatti and Kartak~\cite{RK20b} proved that $16$ is the least integer stock length for which some instance with integer item lengths violates IRUP. The largest gaps $\OPT-\LP$ known before 2026 were far below the value $2$ that a counterexample to MIRUP needs. The record rose from $7/6$~\cite{RST02b} to $6/5$~\cite{RD08} and $77/64$~\cite{RK20}, and in 2023 Ripatti constructed instances with gaps arbitrarily close to $59/48\approx1.229$~\cite{Rip23}. MIRUP itself was established for several classes of instances.
\begin{itemize}[leftmargin=2em]
\item \emph{Few sizes.} Scheithauer and Terno proved it for at most five distinct sizes~\cite{ST95}, and Nitsche, Scheithauer and Terno for at most six~\cite[Prop.~6]{NST98}. Seb\H{o} and Shmonin stated it for seven, with a sketch of the proof~\cite{SS09}. Klose~\cite{Klo10} reports a computer verification up to dimension seven.
\item \emph{Small instances.} Nitsche, Scheithauer and Terno proved MIRUP whenever the total size is at most $4\tfrac34$~\cite[Prop.~5]{NST98}. Rietz, Scheithauer and Terno showed that the gap $\OPT-\LP$ is always below $\max\{2,(\text{volume}+2)/3\}$. Consequently MIRUP holds whenever $\LP\in[0,4.75]\cup(5,5.5]\cup(6,6.25]$~\cite[Thm.~2 and Cor.]{RST02b}.
\end{itemize}
Both papers use the unrestricted LP, in which a pattern may repeat a size beyond its demand. This is also the LP of the present paper. Chan, Simchi-Levi and Bramel~\cite{CSB98} proved $\OPT\le\tfrac43\lceil Z_{\mathrm{LP}}\rceil$, where $Z_{\mathrm{LP}}$ is the value of the set-partitioning LP that forbids repetition. That value can exceed ours, so their bound does not directly yield MIRUP in our sense, even for small values. Meanwhile, the best general upper bound on $\OPT-\LP$ fell from $O(\log^2\OPT)$~\cite{KK82} through $O(\log\OPT\cdot\log\log\OPT)$~\cite{Rot13} to $O(\log\OPT)$~\cite{HR17}.

In 2026 the conjecture was disproved. OpenAI~\cite{OAI26} constructed instances whose additive configuration gap exceeds every constant, with all sizes above $1/6$. Doron-Arad~\cite{DA26} and Song~\cite{Song26} obtained $\Omega(\log^*\OPT)$ gaps and matching hardness, the former even for sizes near $1/3$. Ripatti~\cite{Rip26} constructed $n$ distinct sizes in $(1/4,1/2)$ with gap of order $\sqrt{\log n/\log\log n}$, formalized in Lean. Jansen, Ohnesorge and Pirotton~\cite{JOP26} improved the constant by letting several trees share one list of durations, with total size equal to the LP value. Mehta~\cite{Meh26} had shown that the gap is unbounded under that restriction. All of these constructions are recursive, and even their first counterexamples are enormous. The smallest explicit counterexample we have found in the literature, the gap-two instance of~\cite{Rip26}, has about $3\cdot10^{133}$ items. We know of no earlier result between that number and the small cases above.

This paper asks how small a MIRUP counterexample can be, measured in three ways: the LP value, the optimum, and the number $d$ of distinct sizes. Write
\[
\LP^*=\inf_I\LP(I),\qquad \OPT^*=\min_I\OPT(I),\qquad d^*=\min_I d(I),
\]
where $I$ ranges over all counterexamples, that is, all instances with $\OPT(I)\ge\lceil\LP(I)\rceil+2$. The first two are tied together: $\OPT^*=\lceil\LP^*\rceil+2$ (\cref{cor:optstar}).

\subsection{Results}
\begin{theorem}[\cref{thm:main,cor:min,cor:optstar,cor:d12}]\label{thm:intro-main}
Every instance with $\LP\le 7$ packs into $\lceil\LP\rceil+1$ bins. Every counterexample to MIRUP has $\LP>7$, $\OPT\ge10$ and at least $12$ distinct sizes. The least LP value $\LP^*$ of a counterexample exists, so $\LP^*>7$, and $\OPT^*=\lceil\LP^*\rceil+2$.
\end{theorem}

Relative to the prior results, the new LP values are $(4.75,5]\cup(5.5,6]\cup(6.25,7]$, and the size bound rises from seven to eleven. The proof does not rely on the earlier results.

A chain of elementary reductions (\cref{sec:prelim}) turns ``LP at most~$k$'' into a finite problem. Items of size at most $1/k$ can be discarded and reinserted greedily, at most $k(k-1)$ items remain, and the instance may be sorted and slightly rescaled. A \emph{comparison tree} then settles the finite problem (\cref{sec:trees}). Its internal nodes branch on whether a multiset of items fits in a bin, and each leaf carries an exact integer certificate. A leaf either refutes its branch by a Farkas combination, refutes the LP bound by a dual price vector, or packs every item into $k+1$ bins. Finally, the soundness of the certificate format and every reduction above it are formalized in Lean~4 (\cref{sec:formal}).

The classical route to MIRUP for few sizes takes a basic optimal solution, rounds its positive coefficients up and discards a few of the resulting bins~\cite{ST97,NST98}. Whether enough bins can be discarded depends on an integer \emph{profile problem} that forgets the sizes. We determine its thresholds.

\begin{theorem}[\cref{thm:one,thm:two,ex:harmonic,prop:barrier}]\label{thm:intro-profile}
Let the columns of a rounded support have at most $L$ items.
\begin{enumerate}[label=(\alph*)]
\item In the profile problem, one column can always be discarded from excess mass at least~$2$ if and only if $L\le 10$. The failure at $L=11$ is realized by the ten-size instance with sizes $1/2,\dots,1/11$ and demands $1,\dots,10$.
\item Two columns can always be discarded from excess mass at least~$3$ if $L\le 8$. This fails at $L=9$, and the failure is realized by a thirteen-size instance with $\lceil\LP\rceil=10$, whose columns have at most $\lceil\LP\rceil-1$ items.
\end{enumerate}
\end{theorem}

In a counterexample with the fewest items, columns have at most $\lceil\LP\rceil-1$ items and $\lceil\LP\rceil\ge8$. In that setting the thresholds show that rounding succeeds whenever the support has at most eleven columns, which gives the size bound (\cref{sec:rounding}). \Cref{sec:limits} presents the two instances on which rounding fails. Neither is close to a counterexample. Both contain items of size at most $1/\lceil\LP\rceil$, which a smallest counterexample cannot, and the thirteen-size support cannot be realized with all sizes above $1/42$.

The LP bound and the profile problem also combine to settle a question of Yuan and Sun~\cite{YTS26} about instances of $3m$ items with sizes in $(1/4,1/2)$ whose total size and LP value both equal~$m$. Let $\Delta_d$ be the maximum of $\OPT-m$ over the instances of this kind whose pattern polytope has dimension \emph{at most} $d$, and let $\Phi_s$ be the maximum over those whose demand is a combination of patterns with \emph{at most} $s$ nonintegral coefficients; \cref{ss:triples} gives the definitions. They determined $\Delta_d$ for $d\le10$ and $\Phi_s$ for $s\le11$, and left $\Delta_{11}$ open.

\begin{theorem}[\cref{thm:triples,cor:dim}]\label{thm:intro-triples}
With this notation, $\Delta_d=1$ for $5\le d\le13$, and $\Phi_s=1$ for $6\le s\le14$.
\end{theorem}

The LP bound stops at ceiling seven. Our next result holds for every ceiling $k\ge7$, for instances whose number of large items is close to the maximum $k(k-1)$ (\cref{sec:deficiency}).

\begin{theorem}[\cref{thm:deficiency}]\label{thm:intro-def}
Let $k\ge 7$ and $\LP\le k$. If at least $k(k-1)-\lfloor (k+1)/3\rfloor$ items exceed $1/k$, the instance packs into $k+1$ bins.
\end{theorem}

Its proof combines a dual-feasible rounding function of Fekete--Schepers type~\cite{FS01,CAV10}, a \emph{clipped-savings lemma} (\cref{lem:clipped}) that extracts several full bins from a fractional solution, and cyclic balancing.

At $k=8$ the theorem leaves at most $52$ large items in a counterexample. Together with the thresholds, this locates the first open case, a counterexample with exactly twelve sizes (\cref{sec:twelve}).

\begin{corollary}[\cref{cor:k8m12}]\label{cor:intro-d}
Suppose a counterexample with $12$ distinct sizes exists. Then one with the fewest items among these has $\lceil\LP\rceil=8$, $\OPT=10$, a basic optimal LP solution supported on exactly $12$ patterns with all coefficients in $(0,1)$, and at most $52$ items, all larger than $1/8$.
\end{corollary}

A natural next step is a finite sufficient criterion, the three-discard profile problem at height $7$ (\cref{prob:74}). A positive answer gives $d^*\ge13$. A negative answer would leave the twelve-size case open.

In the other direction, we give an explicit counterexample.

\begin{proposition}[\cref{thm:upper}]\label{prop:intro-upper}
$\LP^*<4.4\cdot10^{37}$ and $d^*<8.7\cdot10^{37}$.
\end{proposition}

Its LP value is an integer $K$, and $\OPT=K+2$. So its gap $\OPT-\LP$ is exactly $2$, the least possible for a counterexample to MIRUP, since every counterexample has $\OPT\ge\lceil\LP\rceil+2\ge\LP+2$. It combines Ripatti's slot trees~\cite{Rip26} with the shared list of durations of Jansen, Ohnesorge and Pirotton~\cite{JOP26}. The new ingredients are an encoding that allows up to fifteen items per bin, unequal root parameters, and branching that depends on rank residues. The proof is formalized in Lean with only the standard axioms.

\subsection{How to read this paper}
Every theorem, proposition, lemma and corollary is proved in Lean and carries a label; the statements in this introduction restate labelled results.
\begin{itemize}[leftmargin=2em]
\item \tier{L} means formalized in Lean with only the standard axioms.
\item \tier{L+N} means the Lean proof additionally trusts \lean{native\_decide} evaluation of a checker on stored data.
\end{itemize}
\Cref{tab:trust} in \cref{sec:formal} collects the labels. The LP bound, the size bound and \cref{thm:intro-triples} are \tier{L+N}. The upper bounds of \cref{prop:intro-upper} are \tier{L}. Some certificates were also checked by independent programs outside Lean, which \cref{tab:trust} names.

\subsection{Related work}
Besides the work above, the closest recent work is a structural study of LP-tight instances by Yuan and Sun~\cite{YTS26}. Its setting is $Rm$ items with sizes near $1/R$ and both total size and LP value equal to~$m$. For three items per bin it shows that $\Phi_s=0$ for $s\le5$ and $\Phi_s=1$ for $6\le s\le 11$. It also shows that seven distinct sizes are necessary and sufficient for a positive gap. \Cref{thm:intro-triples} extends the second range to $s\le14$, by combining \cref{thm:main} with the profile problem. Their ``positive gap'' corresponds to failure of IRUP, not MIRUP.

Our comparison trees are a form of exhaustive case analysis over \emph{order types}: the finitely many consistent outcomes of fit tests. Exhaustive enumeration of order types and the use of DFF-based lower bounds are standard in exact bin packing~\cite{FS01,CAV10,DIM16}. Exact, independently checkable certificates for branch-and-bound computations are well established in integer programming~\cite{CGS17}. For bin packing gaps, Yuan and Sun~\cite[App.~A]{YTS26} certify the terminal matrices of their enumeration by integer identities, while a search program carries out the enumeration that leads to them. In our trees the certificate also covers the case analysis: Lean proves that the branches of an accepted tree are exhaustive. The rounding barrier in \cref{sec:limits} is in the spirit of Eisenbrand, P\'alv\"olgyi and Rothvo\ss~\cite{EPR13}. They showed that, for arbitrary item sizes, the $O(\log^2n)$ bound on the additive gap cannot be improved by any method based on rounding up items. Our barrier is finite and exact, and it concerns a specific and widely used rounding of a basic solution.

Our size bound uses the LP bound to exclude small ceilings. Two older ideas underlie our structural arguments: the residual instances of Scheithauer and Terno, which allow all LP coefficients to be assumed below one~\cite{ST97,NST98}, and their observation that residual instances with $\LP>m-2$ satisfy MIRUP, where $m$ is the support size. \Cref{sec:rounding} refines the latter.

\subsection{Provenance statement}
Nick Etz conceived and directed the research project and takes responsibility for the content of the paper. Astra 6.3 (OpenAI) and Claude Opus 5.6 (Anthropic) contributed substantially to the proof strategy, search programs and certificates, the Lean 4 formalization, and the drafting of the manuscript. Every labelled result is machine-checked in Lean. All data, checkers and the Lean development are in the accompanying repository~\cite{repo}.

\section{Preliminaries and reductions}\label{sec:prelim}

\subsection{Instances and the configuration LP}
An \emph{instance} is a vector $s=(s_1,\dots,s_n)$ with $s_i\in(0,1]$. The indices are \emph{labels}, and different labels may carry equal sizes. A \emph{pattern} is a finite multiset $P$ of labels, with repetition allowed. Its \emph{load} is $s(P)=\sum_{i\in P}s_i$, counted with multiplicity, and $P$ \emph{fits} if $s(P)\le 1$. The \emph{(label) configuration LP} is
\[
\LP(s)=\min\Bigl\{\sum_P x_P:\ x\ge 0 \text{ finitely supported on fitting patterns},\ \sum_P x_P\,\mathrm{mult}_P(i)\ge 1\ \ \forall i\Bigr\}.
\]
We write $\LP(s)\le c$ when some feasible $x$ has $\sum_P x_P\le c$ (\lean{LPle s c}). Patterns may contain a label more than once. This is the unrestricted Gilmore--Gomory LP, the one in which MIRUP was conjectured and disproved. An instance \emph{packs into $m$ bins} if its labels can be partitioned into $m$ fitting sets (\lean{Packs s m}). Then $\OPT(s)$ is the least such~$m$.

The usual formulation works on types: distinct sizes with demands, and patterns as multisets of types. It has the same value.

\begin{lemma}[label and type LPs agree]\label{lem:typelp}\tier{L}
Let the instance have distinct sizes $\sigma_1,\dots,\sigma_d$ with multiplicities $b_1,\dots,b_d$. The value of the type LP, $\min\{\one^\top x: Ax\ge b,\ x\ge 0\}$ over type patterns, equals $\LP(s)$.
\end{lemma}
\begin{proof}
A label solution projects to a type solution by replacing each label with its type. Coverage of each label gives coverage $b_t$ of type~$t$. Conversely, take a type solution~$x$ and a type pattern~$Q$ in its support. Replace $Q$ by the random label pattern obtained by sending each occurrence of each type $t$ in $Q$, independently and uniformly, to one of the $b_t$ labels of type~$t$. Repetitions may occur, which the label LP allows, and the load is unchanged. Each label of type $t$ receives expected multiplicity $\mathrm{mult}_Q(t)/b_t$. Taking expectations and summing with weights $x_Q$ gives a label solution of the same cost covering each label of type $t$ to the extent $(Ax)_t/b_t\ge1$.
\end{proof}

The Lean development works with labels throughout, so its theorems are statements about $\LP(s)$ as defined above.

\subsection{Weak duality, and a catalogue of prices}
Almost every lower bound on $\LP$ in this paper is one inequality.

\begin{lemma}[price bound]\label{lem:price}\tier{L}
Let $p\in\R_{\ge0}^n$ satisfy $\sum_{i\in P}p_i\le 1$ for every fitting pattern~$P$. If $\LP(s)\le c$, then $\sum_i p_i\le c$.
\end{lemma}
\begin{proof}
$\sum_i p_i\le\sum_i p_i\sum_P x_P\mathrm{mult}_P(i)=\sum_P x_P\,p(P)\le\sum_P x_P\le c$.
\end{proof}

We use the following prices.
\begin{enumerate}[label=(P\arabic*),leftmargin=3em]
\item\label{P:vol} \emph{Volume}, $p=s$: so $\sum_i s_i\le\LP$.
\item\label{P:card} \emph{Cardinality}, $p_i=1/(k-1)$ on items with $s_i>1/k$: a fitting pattern holds at most $k-1$ of them, so their number is at most $(k-1)\LP$.
\item\label{P:dff} \emph{Rounded staircase}, $p_i=f_M(s_i)=(\lceil Ms_i\rceil-1)/(M-1)$ for an integer $M\ge2$. On a fitting pattern the numerators are integers with $\lceil Ms_i\rceil-1<Ms_i$, so their sum is an integer strictly below $M\cdot s(P)\le M$, hence at most $M-1$. This is a weakened grid-point version of the Fekete--Schepers dual-feasible functions~\cite{FS01}; see~\cite{CAV10} for the family.
\item\label{P:cert} \emph{Certificate prices}: integer vectors found by search and checked exactly (\cref{sec:trees}).
\end{enumerate}

\subsection{Reductions}
Fix an integer $k\ge 2$ and suppose $\LP(s)\le k$. We want a packing into $k+1$ bins. Call an item \emph{small} if $s_i\le 1/k$ and \emph{large} otherwise.

\begin{lemma}[monotonicity]\label{lem:mono}\tier{L}
Deleting labels does not increase $\LP$. Shrinking sizes, keeping every fitting pattern fitting, does not increase $\LP$.
\end{lemma}
\begin{proof}
Restrict the patterns of a feasible solution to the surviving labels; restriction preserves fitting. For shrinking, the same solution remains feasible.
\end{proof}

\begin{lemma}[reinsertion]\label{lem:reinsert}\tier{L}
If the large items of $s$ pack into $k+1$ bins and $\sum_i s_i\le k$, then $s$ packs into $k+1$ bins.
\end{lemma}
\begin{proof}
Insert the small items one at a time into any bin where they fit. Suppose an item of size $t\le 1/k$ fits nowhere. Then each of the $k+1$ bins has load above $1-t$, so the total size exceeds $(k+1)(1-t)+t=k+1-kt\ge k$, a contradiction.
\end{proof}

Thus it suffices to treat instances consisting of large items, with $\LP\le k$. By~\ref{P:card} there are at most $n\le k(k-1)$ of them. By~\ref{P:vol} their total size is at most~$k$. Relabel so that $s_0\ge s_1\ge\dots\ge s_{n-1}>1/k$.

\begin{lemma}[sorting]\label{lem:sort}\tier{L}
Suppose every sorted instance of $N\le k(k-1)$ large items with $\LP\le k$ packs into $k+1$ bins. Then every instance with $\LP\le k$ packs into $k+1$ bins.
\end{lemma}
\begin{proof}
Combine \cref{lem:mono,lem:reinsert} with the bound~\ref{P:card}. A permutation transports fitting patterns, LP solutions and packings.
\end{proof}

By~\ref{P:vol} the volume inequality $\sum_is_i\le k$ is available at every ceiling. The last reduction makes it strict. Only the certificates at ceiling seven use the strict form (\cref{ss:leaves}).

\begin{lemma}[rescaling]\label{lem:scale}\tier{L}
Let $s$ consist of $N$ large items with $\LP(s)\le k$. There is $c\in(0,1)$ such that $cs$ has exactly the same fitting multisets of size at most $k-1$, still consists of large items, satisfies $\LP(cs)\le k$, and has $\sum_i cs_i<k$. A packing of $cs$ into $k+1$ bins is a packing of $s$.
\end{lemma}
\begin{proof}
There are finitely many multisets of at most $k-1$ labels, and the non-fitting ones have load strictly above~$1$. Choose $c<1$ so close to $1$ that all of them still have load above $1$ and $c\,s_{\min}>1/k$. Multisets of $k$ or more large labels never fit. Hence the fitting families of $s$ and $cs$ coincide, which gives the LP bound and the transfer of packings. Finally $\sum cs_i=c\sum s_i\le ck<k$.
\end{proof}

\begin{remark}
\Cref{lem:scale} is used only at ceiling seven, where $72$ of the $3{,}986{,}964$ linear leaves need the strict volume inequality. It is the only place where we use that \emph{not} fitting is an open condition in the sizes; fitting itself is closed.
\end{remark}

\subsection{Order types}
After these reductions an instance is a point of the polytope-like region
\[
\Omega_{k,N}=\Bigl\{s\in\R^N:\ s_0\ge\dots\ge s_{N-1}>\tfrac1k,\ \ \textstyle\sum_i s_i\le k\Bigr\}
\]
together with the constraint $\LP(s)\le k$. Whether $s$ packs into $k+1$ bins depends only on the \emph{order type} of~$s$: the set of multisets of labels that fit. The same is true of $\LP(s)$. There are finitely many order types. Kartak, Ripatti, Scheithauer and Kurz~\cite{KRSK15} enumerate such classes, defined by the set of feasible patterns, to find the smallest instances that violate the proper form of IRUP. Hence for each fixed $k$ the statement ``$\LP\le k\Rightarrow\OPT\le k+1$'' is a finite statement, though an enormous one. The point of \cref{sec:trees} is to settle it without enumerating order types.

In computations we use the scaled \emph{weights} $w_i=ks_i-1\in(0,k-1]$ (the same quantity is used in \cref{sec:deficiency}). A multiset $P$ fits if and only if
\begin{equation}\label{eq:fit}
\sum_{i\in P}w_i\ \le\ k-|P| ,
\end{equation}
and the volume bound becomes $\sum_i w_i\le k^2-N$.

\section{LP at most seven}\label{sec:trees}

\begin{theorem}\label{thm:main}\tier{L+N}
Let $s\in(0,1]^n$ for any $n$, and let $k\in\{1,\dots,7\}$. If $\LP(s)\le k$, then $s$ packs into $k+1$ bins. In particular every instance with $\LP\le7$ satisfies MIRUP.
\end{theorem}

The case $k=1$ is immediate, so fix $k\ge2$. By \cref{lem:sort} it suffices to show that every $s\in\Omega_{k,N}$ with $N\le k(k-1)$ and $\LP(s)\le k$ packs into $k+1$ bins. At ceiling seven we may also assume $\sum_is_i<k$, by \cref{lem:scale}. At ceilings $2$--$6$ we use only $\sum_is_i\le k$. We describe a finite object, the \emph{comparison tree}, whose acceptance by a simple checker implies this, and prove that the checker is sound. \Cref{ss:mainproof} then combines the accepted trees into a proof of \cref{thm:main}. The design principle is that the search may be arbitrarily clever and untrusted, while the checker is small, exact and formalized.

\subsection{The branching}\label{ss:branching}
Run first-fit decreasing (FFD) on $s$ with $k+1$ bins. Label $r$ is placed into the first open bin where it fits. If none fits and fewer than $k+1$ bins are open, it opens a new bin. If none fits and $k+1$ bins are open, the run \emph{rejects}. A run that never rejects is a packing, so only rejections need to be refuted.

A \emph{state} at depth $r$ records the bins $B_1,\dots,B_b$ containing labels $0,\dots,r-1$. Implicitly it also records the facts the run has learnt. Each $B_j$ fits. For every label $i<r$ and every bin $j$ that was tried before $i$'s bin, the contents of $B_j$ at that moment together with $i$ do not fit. The children of a state are obtained by placing label $r$: into bin $j$ (meaning $B_j\cup\{r\}$ fits while it fails in every earlier bin), into a new bin if $b<k+1$, or a rejection if $b=k+1$. For a given $s$ exactly one child is realized. So the realized states form a path, and the recorded facts along it are true for~$s$.

Two observations keep the tree small. A bin whose contents already have $k-1$ items cannot accept another large item, so it is never tried. Among recorded non-fits with the same bin contents, only the one with the latest (smallest) label matters, since every earlier label is at least as large.

\subsection{Leaves}\label{ss:leaves}
The tree need not follow every state down to depth $N$. At any node, the certificate may close the branch with one of three kinds of leaf. Each is checked in exact integer arithmetic. We describe them in the weights $w_i=ks_i-1$ of \eqref{eq:fit}.

\runin{Linear leaves (Farkas certificates)}
Let $n$ be the last label that the leaf mentions. The leaf may use the following rows. Each recorded fit gives a row $\sum_{i\in P}w_i\le k-|P|$. Each recorded non-fit gives $\sum_{i\in P}w_i>k-|P|$. The weights are positive and at most $k-1$. After a rejection there is also the volume row
\begin{equation}\label{eq:volrow}
\sum_{i\le n}w_i\le k^2-(n+1).
\end{equation}
It follows from $\sum_{i<N}w_i\le k^2-N$, because each of the $N-n-1$ later labels has positive weight. It is not strict, at any ceiling. A linear leaf supplies nonnegative integer multipliers on these rows. The combined right-hand side must be negative, or zero with some strict row used positively. The combined left-hand side must be \emph{nonnegative on the cone of sorted vectors}. Such a combination proves that the rows cannot all hold. The sorting inequalities themselves are handled by the following elementary fact.

\begin{lemma}[gap variables]\label{lem:gaps}\tier{L}
Let $c\in\Z^{n+1}$ and put $C_j=\sum_{i\le j}c_i$. If $C_j\ge 0$ for all $j$, then $\sum_i c_iw_i\ge 0$ for every $w_0\ge w_1\ge\dots\ge w_n\ge 0$.
\end{lemma}
\begin{proof}
With $w_{n+1}=0$, Abel summation gives $\sum_i c_iw_i=\sum_j C_j(w_j-w_{j+1})$.
\end{proof}

At ceiling seven the checker therefore verifies only that the prefix sums of the combined coefficient vector are nonnegative. At ceilings $2$--$6$ the rows are written in the sizes $s_i$ instead of the weights, the certificate lists the sorting rows $s_{i+1}\le s_i$ explicitly, and the checker verifies that every combined coefficient is nonnegative.

Linear leaves can also close a state \emph{before} any rejection has occurred. They then refute every continuation that would eventually reject. For this, label $r$ is reinterpreted as the eventually rejected item $\rho$, which is no larger than any label already placed. The final load $U_j$ of each bin is unknown, but at rejection $U_j>1-s_\rho$. Write $u_j=k(U_j-1+s_\rho)>0$ for the scaled excess. Then each open bin with current contents $B_j$ satisfies
\begin{equation}\label{eq:prefixbin}
\sum_{i\in B_j}w_i+w_\rho-u_j\le k-1-|B_j| .
\end{equation}
The $k+1$ bins and $\rho$ have total size at most $k$, so $\sum_jU_j+s_\rho\le k$. In scaled form this reads
\begin{equation}\label{eq:prefixvol}
\sum_{j=1}^{k+1}u_j-k\,w_\rho\le0 .
\end{equation}
The two formats use \eqref{eq:prefixvol} differently.
\begin{itemize}[leftmargin=2em]
\item At ceilings $2$--$6$ the checker keeps a load variable for every one of the $k+1$ bins. It uses \eqref{eq:prefixvol} as it stands, together with the strict rows $u_j>0$.
\item At ceiling seven the checker keeps $u_j$ only for the open bins and knows only $u_j\ge0$. Dropping the other bins weakens \eqref{eq:prefixvol}. In exchange the row is used in the strict form $\sum_{j\ \mathrm{open}}u_j-k\,w_\rho<0$. This holds because $\sum_is_i<k$, and it is the only place where the strict volume inequality of \cref{lem:scale} enters.
\end{itemize}
In both formats the combined coefficients of the $u_j$ must also be nonnegative.

\runin{Price leaves (dual certificates)}
A price leaf supplies nonincreasing nonnegative integers $p_0\ge p_1\ge\dots\ge p_n\ge0$ with $P=\sum_ip_i>0$. Prices of labels beyond $n$, if any, are~$0$. Represent a multiset of labels by its sorted tuple of indices $c_1\le c_2\le\dots$, so the items run from larger to smaller. Say $c$ \emph{dominates} a recorded non-fit $f$ if $|c|\ge|f|$ and $c_j\le f_j$ for $j\le|f|$. A dominating tuple is at least as heavy as $f$ position by position, so it does not fit.

\begin{lemma}[price leaves]\label{lem:priceleaf}\tier{L}
Suppose $k\cdot p(c)<P$ for every sorted tuple $c$ of length at most $k-1$ over $\{0,\dots,n\}\cup\{\infty\}$ that dominates no recorded non-fit, where $p_\infty=0$. Then the branch contains no instance with $\LP\le k$.
\end{lemma}
\begin{proof}
Let $Q$ be a fitting pattern of an instance in the branch. Map labels beyond $n$ to $\infty$, which leaves its price unchanged. $Q$ has at most $k-1$ labels, and by the remark above its tuple dominates no recorded non-fit. Hence $p(Q)<P/k$. If $x$ is an LP solution of cost at most $k$, then $P\le\sum_Qx_Q\,p(Q)<(P/k)\sum_Qx_Q\le P$.
\end{proof}

The number of tuples is large, about $\binom{n+k-1}{k-1}$, but the checker does not enumerate them.

\begin{lemma}[exact interval scan]\label{lem:scan}\tier{L}
Let tuples be built position by position, and suppose positions $1,\dots,j-1$ have been fixed. The set of recorded non-fits that the partial tuple still dominates changes only when the $j$-th index crosses a value $f_j+1$ for one of those non-fits. Hence it suffices to try, in each maximal interval between consecutive such breakpoints, its smallest admissible index. That index carries the largest price in the interval, and it permits every continuation a larger index in the interval permits. Moreover, if filling all remaining positions at the current price cannot reach $P/k$, no larger index can either. The resulting pruned search finds a violating tuple if one exists.
\end{lemma}
\begin{proof}
Within an interval the dominance status is constant, prices are nonincreasing, and the admissible continuations (indices at least the current one) only shrink as the index grows. The bound in the last sentence follows from monotonicity of prices.
\end{proof}

\runin{Packing leaves (repairs)}
Some branches cannot be refuted, because they contain genuine instances on which FFD fails but some other packing succeeds. A packing leaf is allowed only where the number $a=N-r-1$ of labels after the rejected label $r$ is known. It lists a partition of all labels into $k+1$ cells. For each cell $C$ it gives a Farkas certificate refuting ``$C$ does not fit'' together with the branch constraints. Every cell then fits throughout the branch. The later labels may appear explicitly. At ceilings $2$--$6$ a cell may instead list \emph{placeholder} copies of $r$ in their place, $a$ copies in all. Later labels are no larger, so substituting them preserves fitting.

\runin{Splits and tails}
An internal node may also \emph{split} on whether an extra multiset fits, with a subtree for each outcome. A rejection record may further branch on the number $a$ of labels after the rejected one. It treats $a=0,\dots,A-1$ separately and excludes $a\ge A$ at once by the strengthened volume row
\[
\sum_{i\le r}w_i\ <\ k^2-(r+1)-A ,
\]
which holds because each of the at least $A\ge1$ omitted labels has $w_i>0$. This row is strict even when the total volume equals $k$. In a proof for a fixed $a\ge1$ that uses placeholders, the volume row is strengthened in the same way, with $a$ in place of $A$.

\subsection{Soundness}

\begin{theorem}[soundness]\label{thm:sound}\tier{L}
Let $T$ be a comparison tree accepted by the checker for ceiling $k$. Then every sorted instance of $N\le k(k-1)$ items larger than $1/k$, with $\sum s_i\le k$ and $\LP(s)\le k$, packs into $k+1$ bins. In the ceiling-seven format, $\sum s_i<k$ is assumed and supplied by \cref{lem:scale}.
\end{theorem}
\begin{proof}
Fix such an instance $s$ and run FFD on it with $k+1$ bins. Call a state \emph{realized} if this run reaches it. In a realized state of depth $r$, the bins partition the labels $0,\dots,r-1$, each bin fits, and every recorded fit and non-fit is true for $s$. We prove the following claim. \emph{If the checker accepts the subtree at a realized state, then $s$ packs into $k+1$ bins.} The root is realized and has no recorded facts, so the claim gives the theorem. The tree does not mention $N$, so one tree serves every $N\le k(k-1)$.

The proof is by induction on the height of the subtree. Let the realized state have depth $r$ and bins $B_1,\dots,B_b$.

\emph{Case 1: $r=N$.} All labels are placed, and the bins are a packing. This covers every state of depth $k(k-1)$, where the checker stops, because $N\le k(k-1)$. From now on $r<N$.

\emph{Case 2: the node is a linear leaf.} Continue the run. If it never rejects, it ends in a packing. Suppose instead that it rejects some label $\rho\ge r$. The bins have only grown, so the final load $U_j$ of bin $j$ is at least $s(B_j)$, which gives \eqref{eq:prefixbin}. All $k+1$ bins are open at the rejection and $\rho$ fits in none of them, so $u_j>0$ for every $j$. The labels in the bins and $\rho$ are distinct, so \eqref{eq:prefixvol} holds, strictly if $\sum_is_i<k$. The recorded facts are true, and $w_\rho$ is positive and at most the weight of every placed label. So all rows of the leaf hold with label $r$ read as $\rho$, and the leaf's combination of them is contradictory. Hence the run does not reject. Such a leaf does not show that the state is unreachable. It shows that FFD succeeds from there.

\emph{Case 3: the node is a placement node, and label $r$ is placed.} The run puts $r$ into the first open bin $B_j$ where it fits, or into a new bin if it fits in none and $b<k+1$. In the first case $B_j$ has fewer than $k-1$ items, since $k$ large items never fit together. The checker requires a child for every open bin with fewer than $k-1$ items, and one for a new bin if $b<k+1$. So the child for this placement is present and accepted. Its state is realized. The new facts are that $B_j\cup\{r\}$ fits (or $\{r\}$, for a new bin) and that $r$ does not fit in the earlier bins with fewer than $k-1$ items. All are true, and discarding a recorded fact does no harm. The induction hypothesis applies.

\emph{Case 4: the node is a placement node, and label $r$ is rejected.} Then $b=k+1$, and the checker requires a rejection record. The non-fits of all $B_j\cup\{r\}$ are true and are added to the recorded facts. Let $a=N-r-1$ be the number of later labels. The record has one of two forms.
\begin{itemize}[leftmargin=2em]
\item It is a single proof that does not depend on $a$. It contains no packing leaf, and it uses the volume row \eqref{eq:volrow}, which is true for every $a\ge0$.
\item It is a list of proofs for $a=0,\dots,A-1$, followed by a linear leaf for all $a\ge A$. If $a\ge A$, the strengthened volume row is true, so all rows of that last leaf hold and its combination is contradictory. So $a<A$, and we follow the proof for the actual value of~$a$.
\end{itemize}
It remains to show that an accepted proof, all of whose assumptions are true for $s$, yields a packing. We use induction on the proof.
\begin{itemize}[leftmargin=2em]
\item \emph{Linear leaf.} All its rows hold, and their combination is contradictory. So this leaf does not occur.
\item \emph{Price leaf.} By \cref{lem:scan} the checker's search establishes the hypothesis of \cref{lem:priceleaf}. That lemma contradicts $\LP(s)\le k$. So this leaf does not occur either.
\item \emph{Split on a multiset $P$.} Either $P$ fits or it does not. The checker has accepted a subproof for each outcome, and the one for the true outcome has only true assumptions. The induction hypothesis applies.
\item \emph{Packing leaf.} Here $a$ is known, and the checker has verified that the $k+1$ cells contain each explicit label exactly once, together with the right number of placeholders. Let $C$ be a cell. If $C$ did not fit, its non-fit row would hold along with all other rows, contradicting the linear certificate for $C$. So every cell fits. Now replace the placeholder copies of $r$, one by one, by the later labels $r+1,\dots,N-1$. Each is at most as large as $r$, so every cell still fits. The cells then partition $\{0,\dots,N-1\}$ into $k+1$ fitting sets.
\end{itemize}
In every case $s$ packs into $k+1$ bins, which proves the claim.
\end{proof}

Nothing in the proof uses that the tree was produced by FFD. The heuristic serves only to make the tree small: most branches end in packings that FFD itself finds, and only rejections need certificates.

\subsection{The certificates}
\Cref{ss:discovery} describes how the trees were found. \Cref{tab:trees} summarizes the accepted trees. Ceilings $2$--$6$ share one JSON format and one checker (\lean{Mirup.Cert}). Ceiling $7$ uses a compact integer-stream format with gap variables built in and a separately verified checker (\lean{Mirup.Seven}). The ceiling-seven tree is cut after twelve placements so that its subtrees could be generated in parallel.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$k$ & $k(k-1)$ & states & linear & price & packing & splits & data\\
\midrule
2 & 2 & 2 & 1 & 0 & 0 & 0 & 27\,B\\
3 & 6 & 15 & 11 & 2 & 0 & 1 & 545\,B\\
4 & 12 & 178 & 151 & 14 & 0 & 6 & 7.9\,KB\\
5 & 20 & 3{,}163 & 2{,}765 & 85 & 0 & 85 & 189\,KB\\
6 & 30 & 74{,}760 & 95{,}505 & 2{,}517 & 3{,}660 & 1{,}652 & 8.1\,MB\\
7 & 42 & 2{,}282{,}416 & 3{,}986{,}964 & 127{,}415 & 214{,}194 & 422{,}903 & 20.8\,MB\textsuperscript{$*$}\\
\bottomrule
\end{tabular}
\caption{Accepted comparison trees. ``States'' counts prefix states visited, and ``linear'' counts Farkas certificates, including one per cell of each packing leaf. At ceiling seven, $42{,}210$ rejections carry separate tail records. ${}^*$xz-compressed.}
\label{tab:trees}
\end{table}

\begin{example}[ceiling two]\label{ex:k2}
The whole tree for $k=2$ is the $27$-byte string
\begin{center}\texttt{[3,[0,0,1,3,1,5,1,6,1,7,1]]}.\end{center}
Tag $3$ marks the root, where label $0$ can only open the first bin. Its one child, tag $0$, is a linear leaf; its entries are pairs of a row index and a multiplier. As in \cref{ss:leaves}, label $1$ is read as the eventually rejected item $\rho$. The five rows used are $s_\rho\le s_0$, $s_0\le U_1$, $U_2+s_\rho>1$, $U_3+s_\rho>1$, and the volume bound $s_\rho+U_1+U_2+U_3\le\LP\le2$. With these multipliers they add up to $0<0$. In words: the first bin already holds an item at least as large as $\rho$, and $\rho$ fits in neither other bin, so the total size exceeds $s_\rho+s_\rho+2(1-s_\rho)=2$.
\end{example}

From one ceiling to the next the number of states grows by factors $7.5$, $11.9$, $17.8$, $23.6$ and $30.5$. Two features of the data bear on the structural results. First, the repairs and extra splits at ceiling seven concentrate at intermediate cardinalities. About $80\%$ of both occur at residual item counts $20$--$26$, and none occur above $37$. So the near-maximum-cardinality theorem of \cref{sec:deficiency} (\cref{thm:deficiency}) would remove little of the computation, even though it settles the top of the range. Second, price leaves appear from ceiling three on. They are the only leaves that use the hypothesis $\LP\le k$ beyond the volume bound, and from ceiling six on their number grows faster than the number of states.

\subsection{Finding the certificates}\label{ss:discovery}
We describe the search at ceiling seven; at the lower ceilings it is the same in outline.

\runin{Feasibility and Farkas leaves} At each state the constraints form a linear program in the sizes, with one extra variable: a common slack, at most $1$, in all strict inequalities. A dense simplex method in double precision maximizes the slack. If the maximum is $0$, the state is infeasible and the optimal dual solution is a Farkas combination. Each multiplier $a$ is replaced by a fraction whose denominator is the least $j<50{,}000$ for which $ja$ is within $10^{-6}$ of an integer. After clearing denominators, the integer combination is tested exactly against the integer rows and is recorded only if it is a valid contradiction. If the maximum is positive, the optimal point $\hat s$ is a list of sizes consistent with every comparison made so far, and it guides the rest of the search.

\runin{Prices} At a rejection the search lists the maximal index patterns not excluded by a known nonfit. This is an antichain that is updated one nonfit at a time. It then maximizes the total price of the items, subject to every listed pattern costing at most $1$. If the optimum exceeds $k$, the prices, scaled by $10^9$ and rounded to integers, form a price leaf. Otherwise the dual solution is a fractional packing of cost at most $k$, and the patterns in its support are the candidates for a split.

\runin{Repairs} If there is no price leaf, the search tries to pack the sizes $\hat s$ into $k+1$ bins. It puts the items, in a randomly perturbed decreasing order, into the least loaded bin and improves the result by moves and swaps. It makes up to twelve such attempts, followed by a depth-first search with a limit of $30{,}000$ steps. A packing of $\hat s$ becomes a packing leaf if, for each bin, assuming that the bin does \emph{not} fit is infeasible. If this fails for some bins, the heaviest of them is used for a split.

\runin{Splits} If $\hat s$ is not packed, the search splits on a pattern from the support of the fractional packing. It prefers a pattern whose fitting is already infeasible, because then one branch closes at once. Such a pattern is first strengthened: its items are replaced, by bisection, with smaller ones for as long as its fitting stays infeasible. The resulting nonfit excludes more patterns from the next price problem.

\runin{Unknown tail} A rejected item is followed by an unknown number of smaller items. The search treats the numbers $0,1,2,\dots$ in turn until the volume bound excludes all larger ones.

\runin{Cost} We reran the ceiling-seven search on two processor cores. Visiting all $2{,}282{,}416$ states and recording their certificates took under a minute. The remaining work lies in the $42{,}210$ rejections that the linear constraints alone do not refute. A first pass allowed $220$ search nodes for each, closed all but $845$, and took about two minutes. A second pass allowed $15{,}000$ nodes and also derived splits from prices proportional to $\hat s$, rounded down at $32$ scales. It closed the remaining $845$ in under two minutes, using as many search nodes in total as the first pass used on all $42{,}210$. So the enumeration is cheap, and the difficulty lies in a few hundred rejections that need long chains of splits. The rerun produced a different tree with similar counts, which the C++ checker accepts. The stored certificate combines runs of several variants of the search.

\subsection{Proof of the LP bound, and consequences}\label{ss:mainproof}

\begin{proof}[Proof of \cref{thm:main}]
For $k=1$, $\LP\le1$ forces total size at most $1$, so one bin suffices. For $2\le k\le7$, \cref{lem:sort} reduces the claim to sorted instances of at most $k(k-1)$ large items. \Cref{thm:sound}, applied to the tree of \cref{tab:trees}, settles these, with \cref{lem:scale} at $k=7$.
For an arbitrary instance, apply the case $k=\lceil\LP\rceil$.
\end{proof}

\begin{corollary}\label{cor:min}\tier{L+N}
Every counterexample to MIRUP has $\LP>7$, $\lceil\LP\rceil\ge 8$ and $\OPT\ge10$. The infimum
$\LP^*$ of the LP values of counterexamples is attained, and
\[
7<\LP^*\le K=43\,113\,149\,994\,331\,200\,873\,106\,222\,680\,870\,246\,210 .
\]
\end{corollary}
\begin{proof}
The bounds $\lceil\LP\rceil\ge8$ and $\OPT\ge10$ are immediate from \cref{thm:main}. For attainment, let $k_0$ be the least LP ceiling of a counterexample; it exists by the disproof~\cite{OAI26}. Every counterexample of larger ceiling has LP value above $k_0$, so $\LP^*$ is the infimum over counterexamples of ceiling $k_0$. Given such a counterexample, delete its items of size at most $1/k_0$. By \cref{lem:reinsert} the residual instance still does not pack into $k_0+1$ bins. By \cref{lem:mono} its LP does not increase, and by minimality of $k_0$ its ceiling is still $k_0$. So the infimum is unchanged if we restrict to instances of at most $k_0(k_0-1)$ items larger than $1/k_0$. For these, a fitting multiset has fewer than $k_0$ labels. So both $\LP$ and $\OPT$ are determined by the number of items and the family of fitting count vectors with entries below $k_0$, and there are finitely many such pairs. For each pair the LP has finitely many variables, so its minimum is attained, the feasible set with bounded cost being compact. Hence the infimum is attained by some counterexample, and $\LP^*>7$ by \cref{thm:main}. The upper bound is \cref{thm:upper} in \hyperref[app:upper]{Appendix~\ref*{app:upper}}.
\end{proof}

\begin{corollary}\label{cor:optstar}\tier{L+N}
$\OPT^*=\lceil\LP^*\rceil+2$.
\end{corollary}
\begin{proof}
Put $k=\lceil\LP^*\rceil$, the least LP ceiling of a counterexample. Every counterexample has $\OPT\ge\lceil\LP\rceil+2\ge k+2$. Conversely, among the counterexamples with $\lceil\LP\rceil=k$ take one with the fewest items, and delete an item. By \cref{lem:mono} the LP ceiling does not increase. The rest is therefore not a counterexample, and it packs into $k+1$ bins. Putting the deleted item in a bin of its own gives $\OPT\le k+2$.
\end{proof}

\begin{corollary}[first-fit decreasing]\label{cor:ffd}\tier{L+N}
If $\LP\le5$, then first-fit decreasing uses at most $\lceil\LP\rceil+1$ bins.
\end{corollary}
\begin{proof}
Let $k=\lceil\LP\rceil$. For $k=1$ all items fit in one bin, so let $2\le k\le5$. FFD places the large items first. By \cref{lem:mono} and \ref{P:card} they form a sorted instance of at most $k(k-1)$ items with $\LP\le k$. By \cref{tab:trees} the accepted tree for ceiling $k$ contains no packing leaves. In the proof of \cref{thm:sound}, a rejection can then end only in linear and price leaves, and both contradict the hypotheses. So FFD never rejects a large item. By the argument of \cref{lem:reinsert} each small item fits in one of the $k+1$ bins.
\end{proof}

In Lean, the absence of packing leaves is checked by \lean{native\_decide} on the same stored trees. For comparison, the tight bound of FFD in terms of the optimum is $\tfrac{11}{9}\OPT+\tfrac69$~\cite{DLHT13}. \Cref{cor:ffd} instead compares FFD with the LP value, in a small range.

\begin{remark}[the upper end]\label{rem:upper}
\hyperref[app:upper]{Appendix~\ref*{app:upper}} gives an explicit recursive instance with $\LP=K$, an integer, and $\OPT=K+2$, using $86\,226\,300\,654\,171\,344\,877\,773\,247\,678\,031\,404\,003$ distinct sizes. It adapts Ripatti's slot trees~\cite{Rip26} to an encoding that allows up to fifteen items per bin, with three trees competing for one pool of durations as in~\cite{JOP26}. It has $3K\approx1.29\cdot10^{38}$ items. For comparison, the smallest explicit counterexample in~\cite{Rip26} has three items per bin and about $2.93\cdot10^{133}$ items~\cite[Sect.~5.1]{Rip26}. We expect much smaller counterexamples to exist.
\end{remark}

\section{At least twelve sizes}\label{sec:rounding}

The classical route to MIRUP for few sizes takes a basic optimal solution, rounds its positive coefficients up and discards a few of the resulting bins. In the residual-instance form of Scheithauer and Terno, all coefficients lie in $(0,1)$, rounding up uses $m$ bins for a support of size $m$, and MIRUP follows at once when $\LP>m-2$~\cite{ST97,NST98}. This section asks when \emph{more} bins can be discarded. It isolates the integer problem behind that question, shows when one or two bins can be discarded, and deduces that every counterexample has at least $12$ distinct sizes (\cref{cor:d12}). \Cref{sec:limits} shows by explicit instances where the method fails.

\subsection{Ordered slots and surplus}
Let the instance have types $1,\dots,d$ in decreasing order of size $\sigma_1>\dots>\sigma_d$, with demands $b$. The \emph{equality LP} $\min\{\one^\top x: Ax=b,\ x\ge0\}$ over all patterns has the same value as the type LP of \cref{lem:typelp}, since excess occurrences can be deleted from patterns. Let $x$ be a basic optimal solution of the equality LP. Its positive support has size $m\le d$. A \emph{slot} of type $i$ accepts any one item of size at most $\sigma_i$. Let $B$ be the $d\times m$ matrix of prefix counts: $B_{ij}$ is the number of slots of types $1,\dots,i$ in support column~$j$.

\begin{lemma}[ordered slots]\label{lem:slots}\tier{L}
A multiset $S$ of supported columns, used as bins, accommodates all items if and only if $\sum_{j\in S}B_{\cdot j}\ge Bx$ in every coordinate.
\end{lemma}
\begin{proof}
Necessity: items of the $i$ largest types must occupy slots of those types. Sufficiency: assign items in decreasing order of size, each to any free slot of a type at least as large. By the prefix inequality a free slot always exists.
\end{proof}

Suppose all coefficients lie in $(0,1)$, so rounding up uses all $m$ columns once. Put $y=\one-x\in(0,1)^m$. The \emph{surplus} $E=By=B\one-Bx$ is an integral, nondecreasing vector. By \cref{lem:slots}, a set $D$ of columns can be discarded if and only if $\sum_{j\in D}B_{\cdot j}\le E$. Since $\sum_jy_j=m-\LP$, reaching $\lceil\LP\rceil+1$ bins means discarding $m-\lceil\LP\rceil-1$ columns from a list of excess mass $\sum_jy_j$.

\subsection{The profile problem}
The data $(B,E,y)$ can be normalized so that only integer monotone vectors remain.

\begin{definition}\label{def:profile}
Let $L\ge1$ and $r\ge2$, and put $e=(1,2,\dots,(r-1)L-1)$. The \emph{profile implication} $\Pi(L,r)$ states the following. Let $v_1,\dots,v_N$ be nondecreasing integer vectors in $\{0,\dots,L\}^{(r-1)L-1}$ and $y_1,\dots,y_N\in(0,1]$, with $\sum_jy_j\ge r$ and $\sum_jy_jv_j\le e$. Then some $r-1$ distinct indices $D$ satisfy $\sum_{j\in D}v_j\le e$.
\end{definition}

Extending each vector constantly shows that $\Pi(L+1,r)$ implies $\Pi(L,r)$.

\begin{lemma}[compression]\label{lem:compress}\tier{L}
Suppose all supported columns have at most $L$ slots, $\sum_jy_j\ge r$, and $\Pi(L,r)$ holds. Then some $r-1$ columns can be discarded.
\end{lemma}
\begin{proof}
For $\tau=1,\dots,(r-1)L-1$, let $i(\tau)$ be the last row with $E_i\le\tau$, or $0$ if there is none, and put $v_j(\tau)=B_{i(\tau),j}$, with $B_{0,j}=0$. Each $v_j$ is nondecreasing with entries in $[0,L]$, and $\sum_jy_jv_j(\tau)=E_{i(\tau)}\le\tau$. Let $D$ be the indices supplied by $\Pi(L,r)$. For a row $i$ there are three cases. If $E_i=0$, then $B_{ij}=0$ for every $j$, because all $y_j>0$. If $1\le E_i\le(r-1)L-1$, then $i\le i(E_i)$, so $\sum_DB_{ij}\le\sum_Dv_j(E_i)\le E_i$. If $E_i\ge(r-1)L$, the bound is automatic since $|D|=r-1$.
The proof uses only $\sum_jy_jB_{ij}\le E_i$, and $\Pi(L,r)$ only for families of as many profiles as there are columns.
\end{proof}

The same compression shows that arbitrary nonnegative integer budget sequences, even non-monotone ones, reduce to the standard budget $e$. So $\Pi(L,r)$ is the general form of the problem.

\subsection{Ordered charging and one discard}

\begin{lemma}[ordered charging]\label{lem:charging}\tier{L}
Let $\mu_1,\dots,\mu_s\ge0$ and $0<a_1\le\dots\le a_s$ satisfy $\sum_{j\le p}a_j\mu_j\le\beta_p$ for all $p$, with $\beta_0=0$. Then
\[
\sum_j\mu_j\le\sum_{p=1}^s\frac{\beta_p-\beta_{p-1}}{a_p}.
\]
No monotonicity of $\beta$ is needed.
\end{lemma}
\begin{proof}
With $C_p=\sum_{j\le p}a_j\mu_j$, summation by parts gives $\sum\mu_j=C_s/a_s+\sum_{p<s}C_p(1/a_p-1/a_{p+1})$, a combination with nonnegative coefficients. Replace $C_p$ by $\beta_p$ and sum by parts back.
\end{proof}

\begin{theorem}\label{thm:one}\tier{L}
$\Pi(L,2)$ holds if and only if $H_L-1<2$, that is, if and only if $L\le10$.
\end{theorem}
\begin{proof}
Suppose no single vector satisfies $v_j\le e$. Charge each vector to the first coordinate $\sigma$ with $v_j(\sigma)\ge\sigma+1$, and let $\mu_\sigma$ be the total weight charged to $\sigma$. By monotonicity, every vector charged at some $\sigma\le\tau$ has $v_j(\tau)\ge\sigma+1$. Hence $\sum_{\sigma\le\tau}(\sigma+1)\mu_\sigma\le\tau$. \Cref{lem:charging} with $a_\sigma=\sigma+1$ and $\beta_\tau=\tau$, for $1\le\sigma\le L-1$, gives $\sum_j y_j=\sum_\sigma\mu_\sigma\le H_L-1$. Conversely, the vectors $u_\sigma(\tau)=(\sigma+1)\mathbf 1[\tau\ge\sigma]$ with weights $1/(\sigma+1)$, for $\sigma=1,\dots,L-1$, satisfy $\sum_\sigma u_\sigma(\tau)/(\sigma+1)=\tau$, each violates $e$ at $\sigma$, and their total weight is $H_L-1$. This exceeds $2$ at $L=11$, where $H_{11}-1=55991/27720$, while $H_{10}-1=4861/2520<2$.
\end{proof}

\subsection{Two discards}

\begin{theorem}\label{thm:two}\tier{L+N}
$\Pi(L,3)$ holds for every $L\le8$.
\end{theorem}
\begin{proof}
The proof is a branch-and-bound certificate for $\Pi(8,3)$ with $129{,}287$ integer price leaves. \hyperref[app:pair]{Appendix~\ref*{app:pair}} defines the certificate format and proves the verifier sound. The verifier is written in Lean, its soundness is proved there, and it accepts the certificate under \lean{native\_decide}; an independent C++ verifier also accepts it. So $\Pi(8,3)$ holds by \cref{thm:pair}, and the cases $L<8$ follow from it by monotonicity in $L$.
\end{proof}

For $L\le7$, which is all that the size bound below needs, there is also a smaller certificate with $1{,}186$ leaves, checked by Python and C++.

\subsection{The size bound}

\begin{theorem}\label{cor:d12}\tier{L+N}
Every MIRUP counterexample has at least $12$ distinct sizes.
\end{theorem}
\begin{proof}
Suppose a counterexample with at most $11$ sizes exists, and take one with the fewest items. Put $k=\lceil\LP\rceil$, so $k\ge8$ by \cref{thm:main}.

First, all sizes exceed $1/k$. Otherwise delete the small items. The result has fewer items and at most as many sizes, and by \cref{lem:mono} its LP ceiling is at most $k$. By minimality it packs into $k+1$ bins, and \cref{lem:reinsert} reinserts the small items.

Second, take a basic optimal solution of the equality LP; it has $m\le d\le11$ positive coefficients. Every coefficient is below $1$. If $x_P\ge1$, remove the items of one copy of $P$, truncating $P$ to the demand. The remaining instance has LP at most $k-1$ and fewer items. By minimality it packs into $k$ bins, and adding the bin $P$ gives $k+1$. Hence rounding up uses $m$ bins, and $m\ge k+2$ since we are at a counterexample. With $\sum y=m-\LP\ge m-k=:r$ and columns of height $L\le k-1$, \cref{lem:compress} reduces to $\Pi(k-1,r)$.

The possibilities with $8\le k$ and $k+2\le m\le 11$ are $(k,m)\in\{(8,10),(8,11),(9,11)\}$. For $r=2$, $\Pi(L,2)$ with $L\le 8$ holds by \cref{thm:one}. For $(8,11)$, $r=3$ and $\Pi(7,3)$ holds by \cref{thm:two}. In every case $r-1$ columns can be discarded, leaving $k+1$ bins, a contradiction.
\end{proof}

\subsection{An application: exact-volume triples}\label{ss:triples}
Yuan and Sun~\cite{YTS26} study instances $I$ of $3m$ items with sizes in $(1/4,1/2)$ whose total size and LP value both equal $m$. In their LP a pattern is a set of items, so it cannot use a size more often than $I$ does. Let $s_1,\dots,s_t$ be the distinct sizes of $I$, and let $n\in\Z_{>0}^t$ be the vector of their multiplicities. The \emph{full patterns} of $I$ and their polytope are
\[
Z_I=\Bigl\{p\in\Z_{\ge0}^t:\ \sum_ip_i=3,\ \sum_ip_is_i=1,\ p\le n\Bigr\},\qquad P_I=\operatorname{conv}Z_I .
\]
Because the total size equals the LP value, an optimal LP solution uses only full patterns and covers every item exactly, so $n=\sum_{p\in Z_I}y_pp$ for some $y\ge0$. Two numbers measure the complexity of $I$: the dimension $d(I)=\dim P_I$, and the least number $\rho(I)$ of nonintegral coefficients $y_p$ in such a representation of $n$. Define
\[
\Delta_d=\max\{\OPT(I)-m:\ d(I)\le d\},\qquad \Phi_s=\max\{\OPT(I)-m:\ \rho(I)\le s\}.
\]
Both conditions read ``at most'', so $\Delta_d$ and $\Phi_s$ are nondecreasing. Yuan and Sun prove that $\Phi_s=1$ for $6\le s\le11$ and $\Delta_d=1$ for $5\le d\le10$, and they leave $\Delta_{11}$ open. The LP bound and the profile problem together go three steps further.

Our LP is the unrestricted one, and our theorem drops the condition $p\le n$ as well.

\begin{theorem}\label{thm:triples}\tier{L+N}
Let $n$ be the multiplicity vector of an instance of $3m$ items with distinct sizes $s_1,\dots,s_t$. Suppose $n=\sum_py_pp$ with $y\ge0$, where $p$ ranges over the vectors in $\Z_{\ge0}^t$ with $\sum_ip_i=3$ and $\sum_ip_is_i=1$, and at most $14$ of the coefficients are nonintegral. Then $\OPT\le m+1$.
\end{theorem}

Every representation over $Z_I$ is one of this form, so the theorem applies whenever $\rho(I)\le14$. Hence $\Phi_{14}\le1$.

\begin{proof}[Proof of \cref{thm:triples}]
Call the vectors $p$ in the theorem \emph{full}. Among the representations of $n$ by full vectors, choose one with the fewest nonintegral coefficients, say $r\le14$. Use the integer parts as bins. What remains is an instance with demand vector $b=Ax$, where the $r$ columns of $A$ are full and $x\in(0,1)^r$. Its LP value is at most $h=\sum_jx_j$, and $h$ is an integer because $3h=\sum_ib_i$ is a multiple of $3$. If $r=0$ we are done. It suffices to pack the remainder into $h+1$ bins.

The columns of $A$ are linearly independent. Otherwise some $v\ne0$ has $Av=0$. Every column has three items, so $\sum_jv_j=0$. Moving $x$ along $v$ until a coordinate reaches $0$ or $1$ gives a representation with fewer nonintegral coefficients.

Let $t$ be the number of sizes that occur in $A$. The surplus $E=A(\one-x)=A\one-b$ is integral, and it is positive in each of these $t$ coordinates. So $t\le\sum_iE_i=3(r-h)$. Let $\beta_i=s_i-1/3$. Every full vector $p$ has $\sum_ip_i\beta_i=0$, so every column of $A$ is orthogonal to $\beta$. If $\beta=0$, all remaining sizes are $1/3$ and the remainder packs into $h$ bins. Otherwise $r\le t-1$. Hence
\[
r+1\le3(r-h),\qquad\text{that is,}\qquad h\le\Bigl\lfloor\frac{2r-1}{3}\Bigr\rfloor\le9 .
\]

If $h\le7$, \cref{thm:main} packs the remainder into $h+1$ bins. It applies because our LP allows a pattern to contain a size more often than the remainder does. If $h\ge8$, then $(r,h)$ is $(13,8)$, $(14,8)$ or $(14,9)$, so $q=r-h\in\{5,6\}$. The $r$ columns, each used once, cover the remainder. They have three slots and excess mass $\sum_j(1-x_j)=q$. The implications $\Pi(3,5)$ and $\Pi(3,6)$ hold by \cref{lem:triplecert}, so by \cref{lem:compress} some $q-1$ columns can be discarded. This leaves $r-q+1=h+1$ bins.
\end{proof}

\begin{lemma}\label{lem:triplecert}\tier{L+N}
$\Pi(3,5)$ and $\Pi(3,6)$ hold.
\end{lemma}
\begin{proof}
Let $L=3$ and $r\in\{5,6\}$, and let $\mathcal V$ be the set of nondecreasing vectors in $\{0,\dots,L\}^{(r-1)L-1}$. If $\Pi(L,r)$ fails, there is a \emph{bad list}: vectors $v_j\in\mathcal V$ and weights $y_j\in(0,1]$ with $\sum_jy_j\ge r$ and $\sum_jy_jv_j\le e$, such that no $r-1$ distinct members have sum at most $e$. As in \hyperref[app:pair]{Appendix~\ref*{app:pair}}, where $r=3$, a certificate is a binary tree that refutes every bad list. A node reserves $n$ distinct members $v_{j_1},\dots,v_{j_n}$. It carries sets $D_1,\dots,D_n\subseteq\mathcal V$ with $v_{j_i}\in D_i$, and a set $D_0$ that contains every other member, called \emph{free}. A split asks whether $v_{j_i}\le a$ for one reserved member, or whether some free member satisfies $v\le a$, which is then reserved. Two steps depend on $r$.

\emph{Pruning.} Let $U_i$ be the coordinatewise maximum of $D_i$, and let $G$ be a set of $r-2$ reserved indices. No member $w$ other than the $v_{j_i}$ with $i\in G$ can satisfy
\[
w\le e-\sum_{i\in G}U_i .
\]
Otherwise $w+\sum_{i\in G}v_{j_i}\le e$, and these are $r-1$ distinct members. So all such vectors are removed from $D_0$ and from every $D_b$ with $b\notin G$. This is repeated for all groups $G$. For $r=3$ the groups are single indices and the rule is that of \hyperref[app:pair]{Appendix~\ref*{app:pair}}.

\emph{Price leaves.} A leaf gives an integer $h>0$ and a nonnegative integer vector $p$ with $p\cdot v\ge h$ for all $v\in D_0$. Put $c_i=\min\{p\cdot v:v\in D_i\}$. The checker verifies
\begin{equation}\label{eq:boxleaf}
p\cdot e+\sum_{i=1}^n(h-c_i)_+<rh .
\end{equation}
This is impossible for a bad list. A free member has $y_jh\le y_j\,p\cdot v_j$. A reserved member has $y_{j_i}h\le y_{j_i}\,p\cdot v_{j_i}+(h-c_i)_+$, because $y_{j_i}\le1$. Summing over all members and using $\sum_jy_jv_j\le e$ gives $h\sum_jy_j\le p\cdot e+\sum_i(h-c_i)_+<rh$, which contradicts $\sum_jy_j\ge r$.

Every bad list satisfies the assertion at the root, where $n=0$ and $D_0=\mathcal V$, and at every split it satisfies the assertion of one of the two children. So it would reach a leaf, and no bad list exists. The certificates for $\Pi(3,5)$ and $\Pi(3,6)$ have $704$ and $91{,}377$ price leaves. A checker written and proved sound in Lean accepts both. A Python program and a separate C++ program also check them in exact arithmetic (\texttt{experiments/profile-boxes}).
\end{proof}

\begin{corollary}\label{cor:dim}\tier{L+N}
\[
\Delta_d=1\quad(5\le d\le13),\qquad\Phi_s=1\quad(6\le s\le14).
\]
\end{corollary}
\begin{proof}
For the lower bounds it is enough, by monotonicity, that $\Delta_5\ge1$ and $\Phi_6\ge1$. The instance of~\cite[Prop.~8.1]{YTS26} shows both: it has eighteen items, $m=6$, dimension $5$, six nonintegral coefficients and $\OPT=7$. The upper bound $\Phi_{14}\le1$ was derived from \cref{thm:triples} above. If $d(I)\le d$, then $n/m\in P_I$ is a convex combination of at most $d+1$ points of $Z_I$, by Carath\'eodory's theorem, so $\rho(I)\le d+1$. So $\Delta_{13}\le\Phi_{14}\le1$.
\end{proof}

The Lean statement of \cref{cor:dim} uses the definitions of $Z_I$, $d(I)$ and $\rho(I)$ given here, with the LP over sets of items, and it verifies the eighteen-item instance directly.

\section{Limits of rounding}\label{sec:limits}

The thresholds of \cref{sec:rounding} are sharp, and actual instances realize the failures. We use the notation of that section. The first instance has only ten sizes but tall columns. The second has thirteen sizes and columns as short as those of a smallest counterexample.

\subsection{One discard: the harmonic instance}

\begin{example}[the harmonic instance]\label{ex:harmonic}\tier{L}
Take sizes $1/2,\dots,1/11$ with demands $1,2,\dots,10$, so type $j$ has size $1/(j+1)$. Pattern $j$ consists of $j+1$ items of type $j$ and fills its bin exactly. The basic solution $x_j=j/(j+1)$ covers the demands, and it is optimal because the LP equals the volume:
\[
\LP=\sum_{j=1}^{10}\frac{j}{j+1}=11-H_{11}=\frac{221209}{27720}\approx7.98 .
\]
So $\lceil\LP\rceil=8$, and $\OPT=8$, for example with the bins (listing denominators)
\begin{gather*}
\{4,8,9^3,10^2,11\},\quad \{3,5,6,9,11^2\},\quad \{7,8^2,9^2,10^2,11^2\},\quad \{4,5,7,8,10,11^2\}^2,\\
\{2,3,6\},\quad \{6,7^2,8,9^2,10^2\},\quad \{5,6^2,7,8,10,11\}.
\end{gather*}
Rounding up gives ten bins, while MIRUP needs only nine, so one column should be discarded. In fact any multiset of supported columns that accommodates all items has at least ten members, even with repetitions. A column of type $j$ supplies $j+1$ slots of type $j$. Let $N_t$ be the number of columns of type at most $t$, and $S_t$ the number of slots of type at most $t$ that they supply. By \cref{lem:slots}, $S_t\ge1+2+\dots+t=t(t+1)/2$. A column of type $j\le t$ contributes $j+1$ to $S_t$ and $t-j$ to $\sum_{u<t}N_u$, so
\[
S_t+\sum_{u<t}N_u=(t+1)N_t .
\]
We show $N_t\ge t$ by induction. If $N_u\ge u$ for $u<t$, the left side is at least $t(t+1)/2+t(t-1)/2=t^2>(t+1)(t-1)$, so $N_t\ge t$. In particular $N_{10}\ge10$. In the notation above $y_j=1/(j+1)$, $B_{ij}=(j+1)\mathbf 1[j\le i]$, and $E=(1,2,\dots,10)$. Column $j$ exceeds the surplus first at row $j$, where it needs $j+1$ slots against a budget of $j$.
\end{example}

The instance shows that the rounding method can fail with as few as ten sizes. The compressed profiles are the columns themselves, $v_j(\tau)=(j+1)\mathbf 1[\tau\ge j]$. They are the profiles in the proof of \cref{thm:one} for $L=11$, so the instance realizes the failure of $\Pi(11,2)$. There is no conflict with the proof of \cref{cor:d12}, which uses columns of at most $\lceil\LP\rceil-1$ items. Here $\lceil\LP\rceil-1=7$, while the tallest column has $11$.

\subsection{Two discards at height \texorpdfstring{$\lceil\LP\rceil-1$}{ceil(LP)-1}}

In a counterexample with the fewest items all sizes exceed $1/\lceil\LP\rceil$, by the first step in the proof of \cref{cor:d12}, so columns have at most $\lceil\LP\rceil-1$ items. The following instance respects this height bound and still defeats the rounding.

\begin{proposition}\label{prop:barrier}\tier{L+N}
There is an instance with $13$ distinct sizes and a basic optimal solution, with all thirteen coefficients in $(0,1)$ and every supported pattern exactly full, such that
\begin{enumerate}[label=(\roman*)]
\item $\LP=88177/8820=10-23/8820$ and $\OPT=10$;
\item no multiset of $11$ supported patterns, repetitions allowed, accommodates all items, while $12$ do.
\end{enumerate}
Its columns have at most $9=\lceil\LP\rceil-1$ items, and the associated profiles violate $\Pi(9,3)$.
\end{proposition}

Since $\Pi(L+1,3)$ implies $\Pi(L,3)$, it follows with \cref{thm:two} that $\Pi(L,3)$ holds if and only if $L\le8$.

Capacity is $8820$ in integer units. Types are named $1$--$9$ and $\mathrm A$--$\mathrm D$:
\begin{center}\small
\begin{tabular}{@{}l*{13}{r}@{}}
\toprule
type & 1&2&3&4&5&6&7&8&9&A&B&C&D\\
size & 4410&3780&2940&2205&1764&1470&1260&1140&1050&980&420&252&180\\
demand & 1&4&4&3&4&5&5&6&7&8&14&3&5\\
\bottomrule
\end{tabular}
\end{center}
The support, as strings of types, is
\begin{center}\small\tt
33BBBBBBB\ \ 22CCCCC\ \ 777777BBB\ \ 55555\ \ 22BBB\ \ AAAAAAAAA\ \ 99999999B\\
22DDDDDDD\ \ 11\ \ 666666\ \ 8888888BB\ \ 333\ \ 4444
\end{center}
with $x=\one-y$ and
\[
y=\Bigl(\tfrac{41}{1960},\tfrac25,\tfrac16,\tfrac15,\tfrac{11}{35},\tfrac19,\tfrac18,\tfrac27,\tfrac12,\tfrac16,\tfrac17,\tfrac{313}{980},\tfrac14\Bigr).
\]
Then $Ax=b$ and $\det A=-1066867200$. Every support pattern fills its bin exactly, so the normalized sizes are dual feasible prices and the LP equals the volume. A packing into ten bins is
\begin{center}\small\tt
7788888BD\ \ 558999A\ \ 456ABBBBDDDD\ \ 447999\ \ 36666\\
335BCCC\ \ 27AAABB\ \ 27AAABB\ \ 22BBB\ \ 139B
\end{center}
A Lean enumeration (and independently a Python one) runs through all $\binom{23}{11}=1{,}352{,}078$ multisets of eleven supported columns and finds a violated prefix inequality in each. Twelve columns suffice: columns $1,1,1,2,2,3,3,3,3,4,9,10$.

Here $k=10$, $m=13$, $L=9$, and the surplus is $E=By=(1,3,4,5,6,7,8,9,10,11,13,15,17)$. The compressed profiles have total weight $26483/8820>3$, and every one of the $78$ pairs violates the budget somewhere. This last check, which gives the failure of $\Pi(9,3)$, is proved in Lean by kernel evaluation.

\begin{remark}[scope of the barrier]
The proposition concerns one rounding \emph{of one supplied support}. The instance is not close to a MIRUP counterexample, since $\OPT=\lceil\LP\rceil$. Like \cref{ex:harmonic}, it has items of size at most $1/\lceil\LP\rceil$, so it is not a minimal configuration. In fact the support cannot be realized with all sizes above $1/42$, let alone $1/10$. Its columns are linearly independent, so its dual prices are unique, and wherever the support is optimal every pattern of price above $1$ must fail to fit. The pattern \texttt{228D} has price $148/147$, so $2s_2+s_8+s_D>1$. The column \texttt{22DDDDDDD} fits, so $2s_2+7s_D\le1$, and hence $s_8>6s_D$. The column \texttt{8888888BB} fits, so $s_8\le1/7$, and therefore $s_D<1/42$ (Lean: \lean{Mirup.Paper.barrier\_scope}). Arguments that change the basis, delete small items first, or add realizability constraints are not affected. The finite barrier complements the asymptotic one of Eisenbrand, P\'alv\"olgyi and Rothvo\ss~\cite[Sect.~6]{EPR13}, which concerns rounding items up rather than discarding columns.
\end{remark}

\section{Near-maximum cardinality}\label{sec:deficiency}

By~\ref{P:card}, an instance of large items with $\LP\le k$ has at most $k(k-1)$ items. This section shows by hand that instances close to this maximum always satisfy MIRUP. So at every ceiling $k\ge8$, a counterexample must stay at least $\lfloor(k+1)/3\rfloor+1$ items below the maximum of $k(k-1)$ large items (\cref{cor:52}). At $k=8$ this leaves at most $52$, which \cref{sec:twelve} uses. We call $q=k(k-1)-n$ the \emph{deficiency}.

\begin{theorem}\label{thm:deficiency}\tier{L}
Let $k\ge7$ be an integer and let $s$ be an instance with $\LP(s)\le k$. Let $n$ be the number of items larger than $1/k$. If
\[
0\le q=k(k-1)-n\le\Bigl\lfloor\frac{k+1}{3}\Bigr\rfloor ,
\]
then $s$ packs into $k+1$ bins.
\end{theorem}

\begin{corollary}\label{cor:52}\tier{L}
A counterexample with LP ceiling $k\ge 8$ has at most $k(k-1)-\lfloor (k+1)/3\rfloor-1$ items larger than $1/k$. For $k=8$ this is $52$.
\end{corollary}

At $k=7$ the theorem covers residual counts $40$--$42$, which the ceiling-seven tree also covers independently. For general $k$ the theorem allows a deficiency growing linearly in $k$.

\subsection{Normal form}\label{ss:normal}
By \cref{lem:reinsert} we may delete the small items, so assume all $n$ items exceed $1/k$. Take an LP solution of cost at most $k$ on labels. Make every label covered exactly once, one label $i$ at a time: keep a fraction $1-\theta$ of every pattern and remove $i$ from the remaining fraction $\theta=1-1/\mathrm{cov}(i)$. This sets the coverage of $i$ to $1$, leaves the cost and all other coverages unchanged, and keeps patterns fitting. Then pad with the empty pattern so the total mass is exactly~$k$. Write
\[
w_i=ks_i-1>0 \qquad\text{(the \emph{weight} of item $i$)}.
\]
A set of $k-j$ items fits if and only if its total weight is at most $j$. Total weight is at most $k\cdot k-n=k+q$, by~\ref{P:vol}. Call a pattern \emph{full} if it has $k-1$ labels, and define its \emph{deficiency} to be $k-1-|P|$. Summing deficiencies with the LP weights gives $k(k-1)-n=q$. Hence the full patterns carry mass at least $k-q$.

\begin{lemma}[deficiency inequality]\label{lem:defineq}\tier{L}
$\sum_i(\lceil w_i\rceil-1)\le q$. Consequently there are at most $q$ \emph{heavy} items, meaning items with $w_i>1$. Their total weight $h$ satisfies $h\le q+a$, where $a$ is their number. Full patterns contain no heavy items.
\end{lemma}
\begin{proof}
On a pattern of deficiency $d$ the weight is at most $d+1$. If the pattern is nonempty, the integer $\sum_{i\in P}(\lceil w_i\rceil-1)$ is strictly smaller than the weight, hence at most $d$. The empty pattern contributes $0\le d=k-1$. Sum with the LP weights. Equivalently, this is \ref{P:dff} with $M=k$. The other statements follow, since each heavy item contributes at least $1$.
\end{proof}

\subsection{Three packing tools}

\begin{lemma}[cyclic balancing]\label{lem:balance}\tier{L}
Deal $m\ell$ items of nonnegative weight in nonincreasing order of weight cyclically into $m$ bins. Let $W$ be their total weight and $c$ their maximum weight. Every bin then receives $\ell$ items and weight between $(W-(m-1)c)/m$ and $(W+(m-1)c)/m$. In particular, $m(k-2)$ items of weight at most $1$ each and total weight at most $m+1$ fit into $m$ bins of length $k-2$.
\end{lemma}
\begin{proof}
In each round the first bin receives the largest item of the round and the last bin the smallest. Telescoping over rounds, the first bin exceeds every other by at most $c$, so its weight is at most $(W+(m-1)c)/m$. Shifting the rounds by one bin, the last bin falls short of every other by at most $c$, so its weight is at least $(W-(m-1)c)/m$. The last claim is the case $c\le1$, giving weight at most $2$.
\end{proof}

The second tool is new, as far as we know. It extracts several full bins from a fractional solution, and it does not need repeated copies of one pattern.

\begin{lemma}[clipped savings]\label{lem:clipped}\tier{L}
Let fractional patterns of length $\ell$ and weight at most $1$, all of whose labels lie in a set $U$, carry total mass $F\ge 2t-1$, with every label covered at most once in total. Then the $t\ell$ lightest labels of $U$ can be partitioned into $t$ sets of $\ell$ labels, each of weight at most~$1$. Repetitions within patterns are allowed.
\end{lemma}
\begin{proof}
Counting occurrences, $U$ has at least $F\ell\ge t\ell$ labels. Let $c$ be the $t\ell$-th smallest weight and $R=\ell c-1$. If $R\le0$, any $\ell$ of the $t\ell$ lightest labels weigh at most $\ell c\le1$. Otherwise define clipped savings
\[
z_i=\min\{R,\ (c-w_i)_+\}.
\]
Each pattern $Q$ has $\sum_{i\in Q}(c-w_i)=\ell c-w(Q)\ge R$. Replacing negative terms by $0$ only increases the sum. If some term is at least $R$, clipping it to $R$ still leaves the sum at least $R$. Hence $\sum_{i\in Q}z_i\ge R$. Summing over patterns with at most unit coverage gives $\sum_iz_i\ge FR$. Positive savings occur only at labels lighter than $c$, all of which are among the $t\ell$ lightest labels of $U$. Deal these $t\ell$ labels cyclically by nonincreasing $z_i$ into $t$ groups of $\ell$. By the lower bound in \cref{lem:balance}, with $0\le z_i\le R$, every group sum is at least $(FR-(t-1)R)/t\ge R$. On these labels $c-w_i\ge z_i$, so every group has weight $\ell c-\sum(c-w_i)\le \ell c-R=1$.
\end{proof}

\begin{remark}
Deleting $b$ labels from $U$ destroys at most mass $b$ of patterns, so \cref{lem:clipped} applies to the remaining labels, with the patterns avoiding the deleted ones, as long as $F-b\ge2t-1$. For $t=1$ the lemma is the averaging argument ``some pattern in the support is at least as heavy as the $\ell$ lightest labels''. The clipping step is what makes the bound independent of~$\ell$. Lean: \lean{Mirup.Paper.clipped\_savings\_delete} and \lean{Mirup.Paper.heavy\_pattern}.
\end{remark}

\subsection{Proof of \texorpdfstring{\cref{thm:deficiency}}{the deficiency theorem}}
Let $a$ and $h$ be as in \cref{lem:defineq}. The remaining items are \emph{light}, with weight at most $1$. We shall use $t$ \emph{full bins} (length $k-1$, weight at most $1$), one \emph{special bin} holding the heavy items (or $q$ of them in case (iv) below), and \emph{ordinary bins} of length $k-2$ filled by \cref{lem:balance}.

\emph{One special bin.} For a parameter $t\ge0$, consider one special bin of length $k-q-t$ containing all heavy items, $t$ full bins, and $m=k-t$ ordinary bins. The lengths add up:
\[
(k-q-t)+t(k-1)+(k-t)(k-2)=k(k-1)-q=n .
\]
The special bin fits if its weight is at most $q+t$. The ordinary bins fit, by \cref{lem:balance}, if the weight left for them is at most $m+1$. Since the total weight is at most $k+q$, this holds as soon as the special and full bins together remove weight at least $q+t-1$.

For $t=0,1,\dots$, as long as $t\le a+1$ and $k-q-t-a\ge0$, the \emph{trial} $t$ places in the special bin the heavy items and the $k-q-t-a$ lightest light labels. Trial $t$ \emph{succeeds} if its special bin fits, that is, weighs at most $q+t$. We take the first trial that succeeds and show in each case that the remaining bins can be completed. This covers $q=0$ as well: there are then no heavy items, and by (iii) trial $1$ succeeds.

\emph{(i) A trial $t\ge1$ succeeds.} Delete its $k-q-t-a$ light labels. The remaining full mass is at least $(k-q)-(k-q-t-a)=t+a\ge 2t-1$, since full patterns avoid heavy labels. \Cref{lem:clipped} yields $t$ full bins on the lightest remaining labels. These include the light label that trial $t-1$ used and trial $t$ did not. So the special bin and the full bins together weigh at least as much as the failed trial $t-1$, which is more than $q+t-1$.

\emph{(ii) Trial $0$ succeeds.} Among all sets $J$ of $k-q-a$ light labels with $h+w(J)\le q$, which include the light part of trial $0$, choose one of greatest weight, and let the special bin hold the heavy items and $J$. If $h+w(J)\ge q-1$, the ordinary bins receive weight at most $k+1$ and we are done. Otherwise exchanging a label of $J$ for a heavier light label outside $J$ would raise the weight by less than $1$, keeping it at most $q$, and contradict the choice of $J$. So every light label outside $J$ is at most the average weight in $J$, which is less than $(q-1-h)/(k-q-a)\le (q-1)/(k-q)$. All ordinary weights are below $c=(q-1)/(k-q)$, and their total is at most $k+q$. Cyclic balancing into $k$ ordinary bins works provided $q+(k-1)c\le k$, that is,
\[
(k-1)(q-1)\le(k-q)^2.
\]
This holds for $k\ge 3q-1$. At $k=3q-1$ it reads $q^2+q-1\ge0$, and the difference of the two sides increases with $k$ from there on.

\emph{(iii) Some trial succeeds unless $a=q$, $k=3q-1$ and $h>2q-1$.} If $k\ge q+2a+1$, trial $t=a+1$ is defined. Its light part consists of the $k-q-2a-1$ lightest among the $n-a$ light labels, whose total weight is at most $k+q$. By averaging it weighs at most $1$ as long as
\[
(k-q-2a-1)(k+q)\le k(k-1)-q-a .
\]
Indeed the right side minus the left side expands to $a(2k+2q-1)+q^2\ge0$. Then the trial weighs at most $h+1\le q+a+1=q+t$. Otherwise $k\le q+2a\le 3q\le k+1$, which forces $a=q$ and $k\in\{3q-1,3q\}$. If $k=3q$, trial $t=q$ has no light part and weighs $h\le 2q=q+t$. If $k=3q-1$, trial $t=q-1$ has no light part and succeeds unless $h>2q-1$.

\emph{(iv) The exceptional boundary: $k=3q-1$, $a=q$, $h>2q-1$.} Since $k\ge8$, we have $q\ge3$. Every heavy item contributes exactly $1$ to the deficiency inequality, so $1<w_i\le2$. The light items have total weight less than $k+q-(2q-1)=k-q+1$. Reserve two full bins by \cref{lem:clipped}, with $t=2$ and $F\ge k-q\ge3$. Form $q$ special bins one after another, each containing one heavy item and the $k-4$ lightest light labels still available. Each special bin then has length $k-3$. It fits if its light part weighs at most $1$. Before the last special bin is formed, at least
\[
n-q-2(k-1)-(q-1)(k-4)\ \ge\ (k-4)(k-q+1)
\]
light labels remain. Their weight is less than $k-q+1$, so by averaging the $k-4$ lightest weigh at most $1$. The difference of the two sides is $k-2q+2>0$. The remaining $m=k-q-1$ ordinary bins need exactly the remaining $m(k-2)$ labels.

So families of $q$ disjoint sets of $k-4$ light labels, outside the full bins, whose special bins all fit, exist. Choose one of greatest total weight. If the special bins together weigh at least $2q$, the ordinary bins receive weight at most $k+q-2q=m+1$ and \cref{lem:balance} applies. Otherwise some special bin weighs less than $2$. Exchanging one of its light labels for a strictly heavier unused light label would keep it below $3$, so it would still fit, and would increase the total, contradicting the choice. So no such exchange exists. The light part of that bin weighs less than $1$, and every unused light label is at most its smallest light label, hence at most $1/(k-4)$. The unused light weight is less than $k-q+1=m+2$. By \cref{lem:balance} the largest ordinary bin weighs at most
\[
\frac{m+2+(m-1)/(k-4)}{m}\le 2
\]
for $q\ge3$, since $m=2q-2$ and $k-4=3q-5$. This completes the proof.\qed

\begin{remark}[where $1/3$ comes from]
In the proof above, the constraint $q\le\lfloor(k+1)/3\rfloor$ enters at two points: the boundary analysis in (iii) and (iv), and the inequality $(k-1)(q-1)\le(k-q)^2$ in (ii). The latter alone holds whenever $q\le\rho k$, where $\rho=(3-\sqrt5)/2\approx0.38$ is the smaller root of $\alpha^2-3\alpha+1$. This is best possible: for any $\alpha>\rho$ and all large $k$ it fails for every $q$ with $\alpha k\le q\le k$. Lean: \lean{Mirup.Paper.case\_two\_range}. We expect that pushing past $1/3$ would need more than one special bin in the generic case, but we have not pursued this.
\end{remark}

\section{The first open case: twelve sizes}\label{sec:twelve}

By \cref{cor:d12} the first open number of sizes is twelve. The thresholds of \cref{sec:rounding} and the item bound of \cref{sec:deficiency} now combine to narrow that case to a single LP ceiling, a support of exactly twelve patterns and at most $52$ items. One finite sufficient criterion then remains undecided.

\begin{corollary}\label{cor:k8m12}\tier{L+N}
If a counterexample with $12$ distinct sizes exists, one with the fewest items has $\lceil\LP\rceil=8$, $\OPT=10$, a basic optimal LP solution supported on exactly $12$ patterns with all coefficients in $(0,1)$, and at most $52$ items, all larger than $1/8$. Its compressed profiles violate $\Pi(7,4)$.
\end{corollary}
\begin{proof}
We repeat the proof of \cref{cor:d12}, now with at most $12$ sizes. Minimality is taken among instances with at most $12$ sizes; deleting items may lower the number of sizes, but instances with at most $11$ sizes satisfy MIRUP by \cref{cor:d12}, so the minimal counterexample has exactly $12$. Then $m\le12$. The new pairs are $(8,12)$, $(9,12)$ and $(10,12)$. For $(10,12)$, $r=2$ and $L=9$, and \cref{thm:one} applies. For $(9,12)$, $r=3$ and $L=8$, and \cref{thm:two} applies. Only $(8,12)$ with $r=4$ and $L=7$ remains. The item bound is \cref{cor:52}. For the optimum, delete any item. The rest satisfies MIRUP by minimality and has LP ceiling at most $8$, so it packs into $9$ bins. Hence $\OPT\le10$, and $\OPT\ge10$ since we are at a counterexample.
\end{proof}

So the twelve patterns and the twelve demands form an invertible $12\times12$ system, and this system determines the coefficients.

The argument uses $\Pi(7,4)$ only for exactly twelve profiles, since in the remaining case the support has exactly twelve columns. So if $\Pi(7,4)$ holds for every family of twelve profiles, every instance with at most twelve sizes satisfies MIRUP.

The same argument gives a criterion for any number of sizes.

\begin{proposition}\label{prop:criterion}\tier{L+N}
Let $D\ge1$. Suppose $\Pi(k-1,m-k)$ holds for families of $m$ profiles whenever $k\ge8$ and $k+2\le m\le D$. Then every instance with at most $D$ distinct sizes satisfies MIRUP.
\end{proposition}
\begin{proof}
Take a counterexample with at most $D$ sizes and the fewest items, and put $k=\lceil\LP\rceil$. As in the proof of \cref{cor:d12}, $k\ge8$, all sizes exceed $1/k$, and a basic optimal solution has $m$ columns with $k+2\le m\le D$ and all coefficients below $1$. Its $m$ profiles have height at most $k-1$ and excess mass at least $m-k$. By hypothesis and \cref{lem:compress}, $m-k-1$ columns can be discarded, which leaves $k+1$ bins.
\end{proof}

A search for a violation of $\Pi(7,4)$ as an abstract statement about profiles must range over all families of twelve profiles. A search for a MIRUP counterexample may restrict further, to profiles arising from instances with the properties of \cref{cor:k8m12}: at most $52$ items, all larger than $1/8$, and all twelve coefficients in $(0,1)$.

\begin{remark}\label{rem:pifour}
Assume $\Pi(L,3)$. In an instance of $\Pi(L,4)$, a vector $v$ with $4v\le e$ in every coordinate, or with weight $y_v=1$, can be discarded together with two others. Multiply the weights of the other vectors by $3/(4-y_v)\le1$. Their mass is still at least $3$, and since $(1-y_v)(e-4v)\ge0$ their weighted sum is at most $e-v$. Compressing to these budgets and applying $\Pi(L,3)$ gives two vectors that can be discarded together with $v$. So in a counterexample to $\Pi(L,4)$ every vector has weight below $1$ and exceeds $e/4$ in some coordinate. Lean: \lean{Mirup.Paper.three\_discards\_of\_light}.
\end{remark}

The thresholds of \cref{thm:one,thm:two} give the following \emph{first failure} picture for the rounding method itself. Restricted to $k\ge8$, the least $m$ at which some $\Pi(k-1,m-k)$ fails on $m$ columns is either $12$ or $13$, and the open problem below decides which: every pair with $m\le12$ other than $(8,12)$ holds, and the profiles of \cref{prop:barrier} violate $\Pi(9,3)$ on $13$ columns (Lean: \lean{Mirup.Paper.rounding\_first\_failure}).

\begin{problem}\label{prob:74}
Decide $\Pi(7,4)$ on twelve columns.
\end{problem}

If $\Pi(7,4)$ holds on twelve columns, then $d^*\ge13$. If it fails, the failure identifies an obstruction to the rounding method and a candidate support for a $12$-size counterexample, and the question becomes one of numerical realizability.

\section{Formalization and trust}\label{sec:formal}

\subsection{What is formalized}
The development~\cite{repo} uses the proof assistant Lean~4~\cite{MU21} and its library Mathlib~\cite{Mathlib20}, both in version \texttt{v4.38.0-rc2}. It has about $15{,}000$ lines and no \texttt{sorry}. It proves \cref{thm:main} for $k=1,\dots,7$ in the form stated there (for $k=1$ by the volume bound). The statements are \lean{Mirup.mirup\_le\_two}, \dots, \lean{Mirup.mirup\_le\_seven}, each of the form
\begin{center}
\lean{(s : Fin n} $\to$ \lean{$\mathbb R$) (hpos : $\forall$ i, 0 < s i) (hle : $\forall$ i, s i $\le$ 1)}\\ \lean{(hlp : LPle s k) : Packs s (k+1)}.
\end{center}
The development also proves every other labelled result. The file \lean{Mirup/Paper.lean} contains one declaration for each main result, and \cref{tab:names} matches these declarations to the results of this paper. The repository describes the modules (\texttt{formal/README.md}).

The checker modules for ceiling seven import no Mathlib and are compiled to native code (\texttt{precompileModules}). Everything about real numbers lives in the soundness proofs, which are kernel-checked. The checkers themselves compute only with integers, lists and strings.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Declaration\\
\midrule
\multicolumn{2}{@{}l}{\emph{In the namespace} \lean{Mirup.Paper}}\\
\Cref{lem:typelp} & \lean{type\_lp\_iff\_label\_lp}\\
\Cref{thm:main} & \lean{mirup\_lp\_le\_seven}\\
\Cref{cor:min} & \lean{counterexample\_bounds}, \lean{least\_lp\_attained},\\
 & \lean{least\_lp\_attained\_of\_exists}\\
\Cref{cor:optstar} & \lean{least\_opt}\\
\Cref{cor:ffd} & \lean{ffd\_lp\_le\_five}\\
\Cref{lem:slots} & \lean{ordered\_slots}\\
\Cref{lem:compress} & \lean{compression}\\
\Cref{lem:charging} & \lean{ordered\_charging}\\
\Cref{thm:one} & \lean{one\_discard\_iff}\\
\Cref{thm:two} & \lean{two\_discards\_iff}\\
\Cref{cor:d12} & \lean{twelve\_sizes}\\
\Cref{thm:triples} & \lean{exact\_volume\_fourteen}\\
\Cref{lem:triplecert} & \lean{three\_slot\_profiles}\\
\Cref{cor:dim} & \lean{exact\_volume\_max\_gap}\\
\Cref{ex:harmonic} & \lean{harmonic\_instance}\\
\Cref{prop:barrier} & \lean{barrier\_instance}, \lean{barrier\_basic}\\
\Cref{thm:deficiency} & \lean{deficiency\_theorem}\\
\Cref{cor:52} & \lean{large\_items\_bound}\\
\Cref{lem:defineq} & \lean{deficiency\_inequality}\\
\Cref{lem:balance} & \lean{cyclic\_balancing}\\
\Cref{lem:clipped} & \lean{clipped\_savings}\\
\Cref{cor:k8m12} & \lean{twelve\_size\_structure},\\
 & \lean{twelve\_size\_structure\_optimal},\\
 & \lean{twelve\_size\_opt}\\
\Cref{prop:criterion} & \lean{size\_criterion}\\
\Cref{rem:pifour} & \lean{three\_discards\_of\_light}\\
\Cref{thm:upper} & \lean{explicit\_counterexample}, \lean{not\_mirup}\\
\midrule
\multicolumn{2}{@{}l}{\emph{Supporting lemmas elsewhere}}\\
\Cref{lem:price} & \lean{price\_bound}, \lean{volume\_le}\\
\Cref{lem:mono} & \lean{LPle.comap}, \lean{LPle\_mono}\\
\Cref{lem:reinsert} & \lean{PacksOn.reinsert}\\
\Cref{lem:sort} & \lean{mirup\_of\_sorted}\\
\Cref{lem:scale} & \lean{exists\_scale}, \lean{packed\_of\_strict}\\
\Cref{lem:gaps} & \lean{dot\_nonneg}; at ceiling seven, \lean{telescope}\\
\Cref{lem:scan} & \lean{scan\_sound}, \lean{scan7\_sound}\\
\Cref{lem:priceleaf} & \lean{price\_sound}\\
\Cref{thm:sound} & \lean{checkTree\_sound}, \lean{check\_sound}\\
Packing leaves (\cref{ss:leaves}) & \lean{subst\_one}, \lean{dummies\_pack}\\
\Cref{lem:pairleaf} & \lean{leaf\_sound}\\
\Cref{thm:pair} & \lean{pair\_accepted}, \lean{pi\_eight\_three\_of\_check}\\
\Cref{lem:stagger} & \lean{stagger}\\
\Cref{lem:encode} & \lean{wt\_le\_of\_fits}, \lean{fits\_of\_wt\_le},\\
 & \lean{job\_of\_fits}, \lean{fits\_of\_job}\\
\Cref{lem:lpK} & \lean{lp\_le}, \lean{le\_lp}\\
\bottomrule
\end{tabular}
\caption{Lean declarations for the results of this paper. \lean{least\_lp\_attained\_of\_exists} proves attainment under the hypothesis that some counterexample exists, and \lean{least\_lp\_attained} removes the hypothesis by \cref{thm:upper}.}
\label{tab:names}
\end{table}

\subsection{Trust tiers}
The acceptance statements
\begin{center}\lean{tree$k$\_accepted : checkTree $k$ (parse data$k$) = true}\end{center}
are proved by \lean{native\_decide}. They therefore trust the Lean compiler and runtime in addition to the kernel. \lean{\#print axioms Mirup.mirup\_le\_seven} reports the three standard axioms (\lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}) and one \lean{native\_decide} axiom for the acceptance of the ceiling-seven data. The same holds for each other ceiling. For the size bound, \lean{Mirup.Paper.twelve\_sizes} depends on the three standard axioms and on seven \lean{native\_decide} axioms: the acceptance of the trees for ceilings $2$ to $7$ and of the two-discard certificate of \hyperref[app:pair]{Appendix~\ref*{app:pair}}. The soundness theorems, the reductions and \lean{mirup\_of\_sorted} use the standard axioms only. Kernel-only evaluation is not practical. The parser uses well-founded recursion, which the kernel does not unfold, and even for ceiling two it fails to reduce. Ceiling seven takes about five minutes of native evaluation.

Independently of Lean, every tree was replayed by two earlier integer checkers written against the mathematical description of \cref{sec:trees}. Deliberately corrupted certificates were rejected by the Lean checkers: a changed multiplier, price, tree structure, packing cell, row index or tail record.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{@{}p{0.46\textwidth}p{0.1\textwidth}p{0.36\textwidth}@{}}
\toprule
Result & Tier & Certificate\\
\midrule
Reductions (\cref{lem:price,lem:mono,lem:reinsert,lem:sort,lem:scale}) & \tier{L} & Lean, standard axioms\\
Soundness of trees (\cref{thm:sound}) & \tier{L} & Lean, standard axioms\\
$\LP\le k\Rightarrow\OPT\le k+1$, $k\le7$ (\cref{thm:main}) & \tier{L+N} & Lean and \lean{native\_decide} on data; also replayed by two other checkers\\
Label LP equals type LP (\cref{lem:typelp}) & \tier{L} & Lean, standard axioms\\
Attainment of $\LP^*$, $7<\LP^*\le K$, $\OPT^*=\lceil\LP^*\rceil+2$ (\cref{cor:min,cor:optstar}) & \tier{L+N} & Lean; finite LP minimum by compactness\\
Deficiency theorem, its lemmas and corollary (\cref{thm:deficiency,lem:defineq,lem:balance,lem:clipped,cor:52}) & \tier{L} & Lean, standard axioms\\
Ordered slots, compression, charging, $\Pi(L,2)$ (\cref{lem:slots,lem:compress,lem:charging,thm:one}) & \tier{L} & Lean, standard axioms\\
$\Pi(L,3)$, $L\le8$ (\cref{thm:two}) & \tier{L+N} & $129{,}287$ leaves; Lean checker proved sound (\hyperref[app:pair]{Appendix~\ref*{app:pair}}); also C++\\
Barrier instance (\cref{prop:barrier}) & \tier{L+N} & Lean; \lean{native\_decide} for the $1{,}352{,}078$ eleven-column multisets\\
Harmonic instance (\cref{ex:harmonic}) & \tier{L} & Lean, standard axioms\\
$d^*\ge12$ (\cref{cor:d12}) & \tier{L+N} & Lean, end to end\\
$\Pi(3,5)$ and $\Pi(3,6)$ (\cref{lem:triplecert}) & \tier{L+N} & $92{,}081$ price bounds; Lean checker proved sound; also Python and C++\\
Exact-volume triples (\cref{thm:triples,cor:dim}) & \tier{L+N} & Lean, uses the rows above\\
FFD for $\LP\le5$ (\cref{cor:ffd}) & \tier{L+N} & Lean; \lean{native\_decide} also checks that the trees have no packing leaves\\
Reduction to $(8,12)$, criterion for $D$ sizes (\cref{cor:k8m12,prop:criterion}) & \tier{L+N} & Lean, uses the rows above\\
Counterexample: $\LP=K$, $\OPT=K+2$, $d$ sizes (\cref{thm:upper}) & \tier{L} & Lean, standard axioms; $K$ and $d$ also in Python\\
\bottomrule
\end{tabular}
\caption{How each result is established.}
\label{tab:trust}
\end{table}

\section{Open problems}\label{sec:open}

\runin{Twelve or thirteen}
The sharpest open question is \cref{prob:74}: decide $\Pi(7,4)$ on twelve nondecreasing integer columns of height at most $7$. \Cref{sec:twelve} explains what either answer would give.

\runin{Ceiling eight}
A counterexample with $\lceil\LP\rceil=8$ would have $\OPT\ge10$, at most $52$ items larger than $1/8$ (\cref{cor:52}), and, if it had $12$ sizes and the fewest items among such, the support structure of \cref{cor:k8m12}. Extending \cref{thm:main} to ceiling eight would prove $\LP^*>8$ and $\OPT\ge11$ for every counterexample. By \cref{cor:k8m12} it would also give $d^*\ge13$, without deciding $\Pi(7,4)$.

The hard cases grow faster than the tree. From ceiling six to seven the states grew by a factor of $30$, but the packing leaves by $59$ and the extra splits by $256$. If these factors persisted, ceiling eight would have about $10^8$ states and $10^8$ extra splits. The search at ceiling seven took only minutes (\cref{ss:discovery}), so the main obstacle may be the size of the certificate. The present checker already needs about $5$\,GB of memory at ceiling seven, and ceiling eight would need one that processes the tree in pieces. We know of no mathematical obstruction.

\runin{The gap between $12$ and $10^{37}$}
We expect the lower bounds above to be far from the truth. The upper bounds come from constructions built for asymptotic growth rather than economy. A small explicit counterexample, even one with thousands of sizes, would be valuable. Adversarial searches over half-integral odd-cycle supports at ceilings $8$--$10$ found instances defeating first-, best- and worst-fit decreasing together. Every one of them packed into $\lceil\LP\rceil+1$ bins after a single local repair. This is weak evidence.

\runin{Dense instances}
\Cref{thm:deficiency} covers deficiencies up to about $k/3$. Whether MIRUP holds for all instances of more than $(1-\varepsilon)k(k-1)$ large items, for a fixed $\varepsilon>0$ and all large $k$, is open.

\runin{Exact volume}
By \cref{cor:dim} and the unbounded gaps of Mehta~\cite{Meh26}, the least $d$ with $\Delta_d\ge2$ exists and is at least $14$. In the proof of \cref{thm:triples} with $r=15$, the only case not covered is $h=8$. So $\Delta_{14}=1$ would follow from $\Pi(3,7)$, or from an extension of \cref{thm:main} to ceiling eight.

\appendix
\section{The two-discard certificate}\label{app:pair}

This appendix proves \cref{thm:two} by describing a certificate and its verifier. The verifier is a C++ program of about fifty lines (\texttt{experiments/two-discard/verify.cpp}). It reads the certificate (\texttt{pair.cert}, 16\,MB) and prints \texttt{OK 129287}. The same verifier is also implemented in Lean (\lean{Mirup.Pair.check}); \cref{lem:pairleaf} and the soundness of the pruning steps are proved there as \lean{Mirup.Pair.check\_sound}, and the Lean verifier accepts \texttt{pair.cert} under \lean{native\_decide} in about ninety seconds.

\subsection{Setting}
Fix $L=8$ and $Q=2L-1=15$, and let $e=(1,2,\dots,15)$. Write $\mathcal V$ for the set of nondecreasing integer vectors in $\{0,\dots,8\}^{15}$, ordered componentwise. Suppose $\Pi(8,3)$ fails. Then there are vectors $v_1,\dots,v_N\in\mathcal V$ and weights $y_j\in(0,1]$ such that
\begin{equation}\label{eq:pairhyp}
\textstyle\sum_jy_j\ge3,\qquad \sum_jy_jv_j\le e,\qquad v_i+v_j\not\le e\ \text{ for all } i\ne j .
\end{equation}
Call such a list a \emph{bad list}. The certificate is a binary tree. Each node asserts something about the members of a hypothetical bad list. Every leaf is refuted, so no bad list exists.

\subsection{Domains}
A \emph{domain} is a pair $(U,\mathcal M)$ with $U\in\mathcal V$ and $\mathcal M\subset\mathcal V$ an antichain. It denotes the set
\[
[U,\mathcal M]=\{v\in\mathcal V:\ v\le U\ \text{and}\ m\le v\ \text{for some}\ m\in\mathcal M\}.
\]
A node carries domains $D_0,D_1,\dots,D_n$. Its \emph{assertion} is that the bad list has $n$ distinct \emph{reserved} members $v_{j_1},\dots,v_{j_n}$ with $v_{j_i}\in D_i$, and that every other member lies in $D_0$. Members outside the reserved ones are \emph{free}. Their number is not bounded. The root has $n=0$ and $D_0=[(8,\dots,8),\{0\}]=\mathcal V$, so its assertion holds for every bad list.

\subsection{Pruning}
Before a node is examined, the verifier removes vectors that would complete a fitting pair with a reserved member. For each reserved domain $D_i=(U_i,\cdot)$ and each other domain $D_b$, it removes from $D_b$ the downset $\{w: w\le e-U_i\}$. This is sound. A member $w$ of $D_b$ with $w\le e-U_i$ satisfies $w+v_{j_i}\le w+U_i\le e$, which contradicts \eqref{eq:pairhyp}.

Removing a downset $\{w\le a\}$ from $[U,\mathcal M]$ means replacing each $m\in\mathcal M$ with $m\le a$ by the vectors $m^{(c)}$, one for each coordinate $c$ with $a_c<U_c$, where
\[
m^{(c)}_\tau=\max(m_\tau,\,a_c+1)\ (\tau\ge c),\qquad m^{(c)}_\tau=m_\tau\ (\tau<c),
\]
and then keeping only the minimal elements. Every $w\in[U,\mathcal M]$ with $w\not\le a$ exceeds $a$ at some coordinate $c$. By monotonicity of $w$ it then exceeds $a_c$ at all later coordinates, so it dominates $m^{(c)}$, and $a_c<w_c\le U_c$. Conversely each $m^{(c)}$ lies outside the downset. So the new domain is exactly the old one minus the downset.

\subsection{Nodes}
Each node is one of three kinds.

\runin{Split} A line \texttt{$i$ $a$} with $0\le i\le n$ and $a\in\mathcal V$. If $i\ge1$, the two children assert $v_{j_i}\le a$ and $v_{j_i}\not\le a$. The first child intersects $D_i$ with $\{v\le a\}$: it lowers $U_i$ to $\min(U_i,a)$ and drops the elements of $\mathcal M_i$ not below $a$. This is exact, since any $v\le a$ above some $m$ has $m\le a$. The second child removes the downset of $a$ from $D_i$. If $i=0$, the first child asserts that some free member satisfies $v\le a$. It reserves that member as a new domain $D_{n+1}=D_0\cap\{v\le a\}$ and leaves $D_0$ unchanged for the remaining free members. The second child asserts that no free member satisfies $v\le a$, and removes the downset of $a$ from $D_0$. In both cases the two assertions cover all bad lists satisfying the parent's assertion.

\runin{Empty leaf} A line \texttt{X}. The verifier checks that some reserved domain is empty, which contradicts the assertion. The certificate contains no such leaves.

\runin{Price leaf} A line \texttt{L} followed by nonnegative integers $p_1,\dots,p_{15}\le10^8$. For each domain let $c_i=\min\{p\cdot v: v\in D_i\}$. Since $p\ge0$, the minimum is attained on $\mathcal M_i$, and it is $+\infty$ on an empty domain. Put $h=\min(10^8,c_0)$. The verifier checks
\begin{equation}\label{eq:pairleaf}
p\cdot e+\sum_{i=1}^n(h-c_i)_+\ <\ 3h .
\end{equation}

\begin{lemma}\label{lem:pairleaf}\tier{L}
No bad list satisfies the assertion of a price leaf.
\end{lemma}
\begin{proof}
Each free member has $p\cdot v_j\ge c_0\ge h$, so $y_jh\le y_j\,p\cdot v_j$. Each reserved member has $p\cdot v_{j_i}\ge c_i$, and $y_{j_i}\le1$, so $y_{j_i}h\le y_{j_i}\,p\cdot v_{j_i}+(h-c_i)_+$. Summing and using $\sum_jy_jv_j\le e$ with $p\ge0$ gives $h\sum_jy_j\le p\cdot e+\sum_i(h-c_i)_+<3h$. The left side of \eqref{eq:pairleaf} is nonnegative, so $h>0$, and therefore $\sum_jy_j<3$, contradicting \eqref{eq:pairhyp}.
\end{proof}

\begin{theorem}\label{thm:pair}\tier{L+N}
If the verifier accepts the certificate, then $\Pi(8,3)$ holds, and hence $\Pi(L,3)$ for all $L\le 8$.
\end{theorem}
\begin{proof}
By induction from the root, the assertion of every node reached by a given bad list is true for it, and pruning preserves this. Splits cover both cases, so a bad list reaches some leaf. Empty leaves are contradictory, and price leaves are excluded by \cref{lem:pairleaf}. The verifier consumes the whole certificate and checks that nothing follows it. The extension to $L<8$ is the monotonicity remark after \cref{def:profile}.
\end{proof}

All arithmetic is in 64-bit integers. Each dot product is at most $15\cdot8\cdot10^8$, and the left side of \eqref{eq:pairleaf} is at most $2.4\cdot10^{10}$ plus $10^8$ per reserved domain, far below the overflow bound. The tree has $129{,}287$ price leaves and $129{,}286$ splits. The certificate was produced by a floating-point search (\texttt{gen.cpp}). It chooses splits from a fractional relaxation in which domains are replaced by their minimal elements, and it is not trusted.

For $L\le7$ an independent certificate uses the format of \cref{lem:triplecert} with $r=3$. Its checkers represent domains differently. They enumerate all $\binom{20}{7}=77{,}520$ nondecreasing vectors in $\{0,\dots,7\}^{13}$ explicitly and store each domain as a bitset. The certificate has $1{,}186$ price leaves. It is checked by a Python program and by a separate C++ program that share no code (\texttt{experiments/profile-boxes}).

\section{An explicit counterexample}\label{app:upper}

\begin{theorem}\label{thm:upper}\tier{L}
There is a rational instance with $\LP=K$ and $\OPT=K+2$ that uses $d$ distinct sizes, where
\begin{align*}
K&=43\,113\,149\,994\,331\,200\,873\,106\,222\,680\,870\,246\,210,\\
d&=86\,226\,300\,654\,171\,344\,877\,773\,247\,678\,031\,404\,003 .
\end{align*}
In particular $\LP^*\le K$ and $d^*\le d$.
\end{theorem}

\runin{Idea} A packing into $K+1$ bins can leave at most fourteen durations outside jobs, because every bin that is not a job weighs at most $14$ and the total weight is $15K$. Each of the three trees forces at least five such durations. The branching numbers are chosen so that if a tree loses fewer than five, a descent through its seven levels produces seven jobs through one point, which contradicts a cut bound of six.

The construction follows Ripatti's slot trees~\cite{Rip26}: the geometry of \hyperref[ss:geom]{Appendix~\ref*{ss:geom}}, the grouping of ranks, the cut bound and the descent argument are his. The pool of durations shared by several trees is taken from Jansen, Ohnesorge and Pirotton~\cite[Sect.~3]{JOP26}; competing trees already appear in the disproof~\cite{OAI26}, as described in~\cite{Rip26}. The changes are an encoding that allows up to fifteen items per bin, unequal root parameters, and branching numbers that depend on each path's rank residues. They reduce the size from about $2.93\cdot10^{133}$ items to $3K\approx1.29\cdot10^{38}$ items. Our slot lengths depend only on the visiting order and grow faster than Ripatti's, which shortens the geometric argument. The theorem is formalized in Lean (\lean{explicit\_counterexample}) for exactly the instance described here. Independently, a short program (\texttt{experiments/explicit-counterexample/verify\_gap.py}) checks the finite arithmetic: the catalogue of weight-$15$ bins, the final packing and the values of $K$ and $d$.

\subsection{Three slot trees}\label{ss:geom}
There are three ordered trees, indexed $j=1,2,3$. Each internal node $u$ has a depth $p\in\{0,\dots,6\}$, a \emph{parameter} $C_u\ge1$ and a \emph{residue} $z_u\in\{0,\dots,5\}$. The root of tree $j$ has $(C,z)=(5j,0)$. A node with parameter $C$ has $6C$ \emph{slots}, indexed $0,\dots,6C-1$ from left to right, each containing one child. Children at depth $7$ are \emph{leaves}. For $p<6$, child $i$ of a node $(p,z,C)$ has residue $(z+i)\bmod 6$ and parameter
\begin{equation}\label{eq:param}
C_i=C+\sum_{m=0}^{i}\mathbf 1\bigl[6\mid z+p+m\bigr]+\sum_{m=0}^{i-1}\Bigl(4-p+\Bigl\lceil\frac{((z+m)\bmod 6)+p+1}{6}\Bigr\rceil\Bigr).
\end{equation}
Each summand of the second sum is nonnegative because $p\le5$. Let $k_j$ be the sum of the parameters of the internal nodes of tree $j$, and $K=k_1+k_2+k_3$.

Since \eqref{eq:param} gives $C_i\le C+(i+1)+8i\le61C$, all parameters are at most $\beta=15\cdot61^7$. Define slot lengths
\begin{equation}\label{eq:lengths}
\lambda_0=18\beta+1,\qquad \lambda_{r+1}=6\beta\bigl(6\beta(\lambda_r+1)+1\bigr)+1 .
\end{equation}
Visit the internal nodes of tree~1, then tree~2, then tree~3, each in left-to-right postorder, and number them $0,1,2,\dots$ in this order. Let $u$ be the node with number $r$, and let it have $b=6C$ children of widths $w_0,\dots,w_{b-1}$, where leaves have width $1$. Its slots have length $L_u=\lambda_r$, and its window has width
\[
W_u=b(L_u+1)-1 .
\]
In local coordinates slot $i$ is $[S_i,S_i+L_u]$ with $S_i=i(L_u+1)$. Child $i$ is placed with its left end at $S_i+o_i$, where $o_{b-1}=1$ and $o_i=o_{i+1}+w_{i+1}+2$. Each root starts at $0$. All coordinates are integers.

The lengths are chosen so that two facts hold. First, the window of node $r$ is shorter than every slot of a node visited later, in any tree, because $W_u<6\beta(\lambda_r+1)<\lambda_{r+1}$. Second, every child lies strictly inside its slot. Indeed, each child is a leaf or was visited before $u$, so
\[
1+\sum_i(w_i+2)\le\lambda_r ,
\]
by \eqref{eq:lengths}: at depth $6$ the left side is $1+3b\le18\beta+1$, and at smaller depth $w_i+2\le6\beta(\lambda_{r-1}+1)+1$. In particular $o_0+w_0<L_u$, and $o_i+w_i\le o_0+w_0$ for every $i$.

\begin{lemma}[staggering, after~{\cite[Lemma~2]{Rip26}}]\label{lem:stagger}\tier{L}
Every interval $[x,y]$ inside the window of $u$ with $x,y$ integers and $y-x\ge L_u$ contains the window of a child of $u$.
\end{lemma}
\begin{proof}
Use local coordinates. Child $b-1$ starts at $S_{b-1}+1$. If $x>S_{b-1}+1$, then $y>S_{b-1}+1+L_u>W_u$, which is impossible. So there is a least $i$ with $x\le S_i+o_i$, and it remains to see that $S_i+o_i+w_i\le y$. For $i=0$ this holds since $o_0+w_0<L_u\le y$. For $i\ge1$ we have $x\ge S_{i-1}+o_{i-1}+1=S_i-L_u-1+o_i+w_i+3$, so $y\ge x+L_u>S_i+o_i+w_i$.
\end{proof}

\subsection{Lists, sizes and the LP}
Fix a tree $j$. Its $6k_j$ slot starts are distinct, and so are its slot ends. Sort each list and cut it into consecutive groups of six. Retain the first start and the last end of each group. This gives $k_j$ \emph{start labels} and $k_j$ \emph{end labels}. Each node $u$ contributes $C_u$ \emph{duration labels} of length $L_u$, and durations from all three trees form one pool. A \emph{job} of tree $j$ is a triple of a start label $s$ and an end label $e$ of tree $j$ and a duration $\ell$ of any tree, with $s+\ell\le e$.

Let $M=\lambda_N$, where $N$ is the number of internal nodes of the three trees. It exceeds every coordinate and every duration. Give each label an integer weight $\omega$, an offset $a$ and a coordinate $c$:
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
label & $\omega$ & $a$ & $c$\\
\midrule
duration $\ell$ & $8$ & $-2$ & $\ell$\\
start of tree $j$ & $j$ & $1$ & $s$\\
end of tree $j$ & $7-j$ & $1$ & $-e$\\
\bottomrule
\end{tabular}
\end{center}
The size of a label is $\bigl(\omega+(a+c/(100(M+1)))/100\bigr)/15$.

\begin{lemma}\label{lem:encode}\tier{L}
A multiset of labels of total weight at most $14$ fits, one of weight at least $16$ does not, and one of weight exactly $15$ fits if and only if it is a job.
\end{lemma}
\begin{proof}
All sizes exceed $1/16$, so at most $15$ labels fit. On at most $15$ labels the perturbation terms total less than $0.31$ in absolute value, which settles weights other than $15$. For weight $15$ the integer part of the perturbation is $\sum a$, equal to the number of endpoints minus twice the number of durations. A weight-$15$ multiset contains at most one duration. Without one, $\sum a$ is the number of labels. With one, the remaining weight $7$ needs at least two endpoints, so $\sum a\ge0$, with equality exactly for one start and one end of weights summing to $7$: $\{1,6\}$, $\{2,5\}$ or $\{3,4\}$, a start and an end of the same tree. The coordinate part has absolute value below $0.15$. So a weight-$15$ bin fits if and only if it is a start of some tree $j$, an end of the same tree and a duration with $s+\ell-e\le0$.
\end{proof}

\begin{lemma}\label{lem:lpK}\tier{L}
$\LP=K$.
\end{lemma}
\begin{proof}
By \cref{lem:encode} the prices $\omega/15$ are dual feasible, and they sum to $\sum_jk_j(j+(7-j)+8)/15=K$. Conversely, give each original slot $[S,S+L]$ of tree $j$ the job consisting of the retained start of its start group, a duration label of its own node, and the retained end of its end group, with weight $1/6$. Distribute the $6C$ slots of a node evenly over its $C$ duration labels. The retained start is at most $S$ and the retained end at least $S+L$, so each triple is a job. Each label is covered exactly once, and the cost is $\sum_u 6C_u/6=K$.
\end{proof}

\subsection{\texorpdfstring{$K+1$}{K+1} bins do not suffice}
Suppose a packing into $K+1$ bins exists, and let $k_j-d_j$ be the number of its bins that are jobs of tree $j$. These bins weigh $15$ each, and by \cref{lem:encode} the others weigh at most $14$. The total weight is $15K$, and $r=d_1+d_2+d_3$ durations lie outside jobs. Hence $15K\le15(K-r)+14(r+1)$, so $r\le14$. We show $d_j\ge5$ for $j=3,2,1$ in turn, which gives $r\ge15$, a contradiction. Fix $j$, assume $d_l\ge5$ for $l>j$, and suppose $d_j\le4$.

\runin{Cut bound} Let $x$ be a point that is not a slot endpoint of tree $j$. Let $a$ and $c$ be the numbers of original starts and ends of tree $j$ left of $x$, so $a-c\le7$ is the number of slots containing $x$. At most $\lceil a/6\rceil$ retained starts lie left of $x$, and at least $\lfloor c/6\rfloor-d_j$ jobs of tree $j$ end left of $x$. Every job starts no later than it ends, so the number of jobs of tree $j$ containing $x$ is at most
\begin{equation}\label{eq:cut}
\Bigl\lceil\frac a6\Bigr\rceil-\Bigl\lfloor\frac c6\Bigr\rfloor+d_j .
\end{equation}
Writing $c=6u+\rho$, this is $\lceil(\rho+a-c)/6\rceil+d_j\le2+4=6$.

\runin{Residues} For a node $u$ of depth $p$ and residue $z$, the number of starts of tree $j$ left of the window of $u$ is congruent to $z+p$ modulo $6$. This follows by induction, since every subtree has a multiple of six slots. Hence the start of slot $m$ of $u$ is retained if and only if $6\mid z+p+m$. Likewise, just right of the window of child $m$ of $u$ there are $c\equiv z+m$ ends to the left, and $p+1$ slots contain the point.

\runin{Long jobs} Fix an internal node $v$ of tree $j$ with window $[\alpha,\beta]$. Call a job \emph{long} if its duration is at least $L_v$. The durations of length at least $L_v$ are the $C_v$ labels of $v$, the $A$ labels of nodes of tree $j$ visited after $v$, and all labels of trees $l>j$. Trees $l<j$ cannot use them, since their windows are narrower than $L_v$. At most $r$ of these durations are outside jobs, and trees $l>j$ use at most $\sum_{l>j}(k_l-d_l)$. Original ends right of $\beta$ belong to nodes visited after $v$, so they form a suffix of at most $6A$ ends, which contains at most $A$ retained ends. So at least
\[
C_v-r+\sum_{l>j}d_l\ \ge\ C_v-14+5(3-j)\ =\ C_v-5j+1
\]
long jobs of tree $j$ end at or before $\beta$.

\runin{Descent} We select one job at each depth along a root-to-leaf path. At the current node $v$, previous jobs have been selected at the strict ancestors of $v$, and each contains the window of $v$. We count long jobs of tree $j$ that end by $\beta$ but start before $\alpha$. Each such job starts at an original start in one of two places.
\begin{itemize}[leftmargin=2em]
\item In slot $m\le i$ of a strict ancestor $u$, where the path to $v$ passes through slot $i$ of $u$. By the residue rule, at most $\sum_{m\le i}\mathbf 1[6\mid z_u+p_u+m]$ such starts are retained.
\item In the subtree of child $m<i$ of such an ancestor $u$. Such a job exits that child's window, because its duration exceeds the window's width. So it contains the point $x$ just right of the window. By the residue rule and \eqref{eq:cut}, at most $\lceil(((z_u+m)\bmod6)+p_u+1)/6\rceil+4$ jobs contain $x$. The $p_u$ jobs selected above $u$ also contain $x$ but start outside the child. So at most $4-p_u+\lceil(((z_u+m)\bmod6)+p_u+1)/6\rceil$ jobs start in the child.
\end{itemize}
By \eqref{eq:param} these bounds telescope along the path to at most $C_v-C_{\mathrm{root}}=C_v-5j$. So at least one long job of tree $j$ lies inside $[\alpha,\beta]$. It is new: each earlier selection has length at least $L_u$ for a strict ancestor $u$, which exceeds the width of the window of $v$. Its length is at least $L_v$, so by \cref{lem:stagger} it contains the window of a child of $v$. Continue from that child.

After seven selections the window of a leaf lies in seven jobs of tree $j$. Its midpoint is not an integer, so it is not a slot endpoint, and it lies in seven jobs, contradicting the cut bound. Hence $d_j\ge5$.

\subsection{\texorpdfstring{$K+2$}{K+2} bins suffice}
For completeness, in each node of each tree request the slots with indices $5,11,17,\dots$, each with a duration label of its own node. A prefix of $a$ original starts contains the first $a_u$ slots of each node $u$ and $\sum_u\lfloor a_u/6\rfloor\le\lceil a/6\rceil$ requests, so starts can be assigned greedily in increasing order. A prefix of $c$ original ends contains $(c-R)/6$ requests, where $R=\sum_u(c_u\bmod 6)$, and $\lfloor c/6\rfloor$ retained ends. So each complementary suffix lacks $\lfloor R/6\rfloor$ ends. Only nodes whose windows straddle the cut have nonzero residue, at most one per depth, so $R\le35$ and the shortage is at most $5$. Deleting the five requests of each tree with the latest ends leaves a greedy assignment of ends. This gives $K-15$ jobs. What remains is $15$ durations and five labels of each weight $1,\dots,6$. They fit into $17$ bins of weights $(8,6)$, $(8,5,1)$ and $(8,4,2)$, five each, plus $(3,3,3)$ and $(3,3)$. Hence $\OPT=K+2$.

\subsection{Counting}
Starts within a tree are distinct, and so are ends. The six endpoint classes have distinct weights, and durations of different nodes have different lengths. So the number of distinct sizes is $d=2K+N$, where $N$ is the number of internal nodes. For fixed $(p,z)$, the sum of $C$, or of $1$, over a subtree rooted at a node with parameter $C$ is a polynomial in $C$ of degree at most $7-p$. Indeed, writing $i=6u+t$, the child parameter in \eqref{eq:param} is affine in $(C,u)$ for each fixed $t$, and summing over $u<C$ raises the degree by one. The program evaluates these polynomials by forward differences and finds $K$ as stated and $N=665\,508\,943\,131\,560\,802\,316\,290\,911\,583$, hence $d=2K+N$.

\end{document}